\documentclass[11pt,reqno]{amsart}

\usepackage[margin=1.25in]{geometry}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{microtype}

\usepackage[dvipsnames,svgnames,x11names]{xcolor}
\usepackage{tikz}
\usetikzlibrary{calc,arrows.meta,decorations.pathreplacing,patterns,positioning}

\colorlet{bindA}{black}
\colorlet{fillC}{black!8}

\usepackage{amsmath,amssymb}
\usepackage{mathrsfs}
\usepackage{stmaryrd}
\usepackage{enumitem}
\usepackage{graphicx}
\usepackage{float}
\usepackage{xspace}
\usepackage{calc}
\usepackage[colorlinks=true,linkcolor=MidnightBlue,citecolor=MidnightBlue,urlcolor=MidnightBlue]{hyperref}
\hypersetup{
  pdftitle={A Sharp Localized Min-Max Theorem for Free Boundary Minimal Hypersurfaces},
  pdfauthor={Xinze Li},
  pdfsubject={Localized free boundary min-max theory on complete manifolds},
  pdfkeywords={free boundary minimal hypersurfaces, min-max theory, localization, Morse index},
  pdfdisplaydoctitle=true,
  bookmarksopen=true,
  bookmarksopenlevel=1
}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{notation}[theorem]{Notation}
\newtheorem{example}[theorem]{Example}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\counterwithin{figure}{section}
\counterwithin{table}{section}
\counterwithin{equation}{section}

\newcommand{\Vol}{\mathrm{Vol}}

\newcommand{\R}{\mathbb{R}}

\newcommand{\Z}{\mathbb{Z}}

\newcommand{\N}{\mathbb{N}}

\DeclareMathOperator{\diam}{\textbf{diam}}

\newcommand{\rms}[1]{\mathcal{M}^{k}}

\newcommand{\llrr}[1]{\llbracket #1 \rrbracket}

\newcommand{\fcy}{\mathcal{Z}}

\DeclareMathOperator{\Per}{Per}

\newcommand{\Win}{W_{\mathrm{in}}}
\newcommand{\Word}{W_{\mathrm{ord}}}
\newcommand{\Xtan}{\mathfrak X_{\mathrm{tan}}(M)}
\newcommand{\dmass}{d_{\mathbf M}}
\newcommand{\good}{\mathscr G}
\newcommand{\pairs}{\mathscr A_r}
\newcommand{\aug}{\mathcal K_\Lambda}
\newcommand{\crit}{\mathcal C}
\newcommand{\statL}{\mathcal S_L}
\newcommand{\inda}{\operatorname{ind}}
\newcommand{\intM}{\operatorname{int}M}

\begin{document}

\title[Sharp localized free boundary min-max]{A Sharp Localized Min-Max Theorem for\\ Free Boundary Minimal Hypersurfaces}

\author{Xinze Li}
\address{Department of Mathematics, University of Toronto, Toronto, ON, Canada}
\email{lixinze@math.utoronto.ca}
\date{December 2026. Preprint for discussion.}


\begin{abstract}
Let $M^{n+1}$ be connected, complete and noncompact with smooth nonempty boundary, where $2\leq n\leq6$. For a bounded open set $U$ with smooth boundary, let $W(U)$ be the width of paths of fillings from $\varnothing$ to $U$. If $W(U)>\mathcal H^n(\partial U\cap\operatorname{int}M)$, there is a complete, connected, almost properly embedded free boundary minimal hypersurface meeting $\overline U$, with area at most $W(U)$ and Morse index at most one. The strict inequality is sharp, as shown by the Euclidean half-space. The key estimate controls the perimeter cost of completing an almost full filling by the volume still missing, up to an arbitrarily small error. It yields a sharp non-escape estimate and a localized almost-minimizing selection in the original metric.
\end{abstract}

\maketitle

\section{Introduction}
\label{ch:intro}

On compact manifolds with boundary, Li--Zhou~\cite{LZ17} obtain free boundary minimal hypersurfaces by min-max. On a noncompact manifold the critical slices can lose their area at infinity. Chambers--Liokumovich~\cite{CL20} prevent this loss in the boundaryless setting by assuming a quantitative gap between the width of a target region and the area of its boundary. We establish a localization criterion at the natural lower bound for the width in the free boundary setting.

Let $U$ be a bounded open subset of $M$ with smooth boundary, and write
\[
\partial_I U=\partial U\cap\intM,\qquad
W(U)=\inf_{\{E_t\}}\max_{t\in[0,1]}\Per(E_t),\qquad E_0=\varnothing,\quad E_1=U.
\]
The perimeter $\Per$ counts boundary in $\intM$. The infimum runs over admissible paths of Caccioppoli sets (Definitions~\ref{def:paths} and~\ref{def:widths}), whose intermediate fillings may extend beyond $U$. The last filling gives $W(U)\ge\Per(U)$. For a smooth domain, $\Per(U)=\mathcal H^n(\partial_I U)$.

\begin{theorem}[Sharp localized free boundary min-max]\label{thm:main}
Let $(M^{n+1},g)$ be a connected, complete, noncompact Riemannian manifold with smooth nonempty boundary, $2\le n\le6$. Let $U\subset M$ be a nonempty bounded open set with smooth boundary such that
\begin{equation}\label{eq:main-hypothesis}
\mathcal H^n(\partial_IU)<W(U).
\end{equation}
Then there exists a complete, connected, smooth, almost properly embedded free boundary minimal hypersurface $(\Sigma,\partial\Sigma)\subset(M,\partial M)$ such that
\[
\mathcal H^n(\Sigma)\le W(U),\qquad \inda(\Sigma)\le1,\qquad
\Sigma\cap\overline U\ne\varnothing.
\]
\end{theorem}

Here $\inda(\Sigma)$ is the Morse index for ambient deformations tangent to $\partial M$ (Definition~\ref{def:fbmh}); the boundary of $\Sigma$ may be empty, and $\Sigma$ may touch $\partial M$ at interior points. No orientability of $M$, no connectedness of $U$ and no contact between $\overline U$ and $\partial M$ is assumed.

The strict inequality in~\eqref{eq:main-hypothesis} cannot be relaxed.

\begin{example}\label{ex:half-space}
Let $M=\{x\in\R^{n+1}:x_{n+1}\ge0\}$ with the Euclidean metric, and let $U$ be a bounded smooth domain. Sweep $U$ by the fillings $U\cap\{x_1<t\}$. For any point of the moving face in $\intM$, the ray in the positive $e_1$ direction leaves $U$ through $\partial_IU\cap\{x_1>t\}$. Orthogonal projection onto $\{x_1=t\}$ bounds the area of the moving face by the area of that part of $\partial_I U$. Thus for almost every $t$,
\begin{align*}
\Per\bigl(U\cap\{x_1<t\}\bigr)
&\le\mathcal H^n\bigl(\partial_IU\cap\{x_1<t\}\bigr)
    +\mathcal H^n\bigl(\partial_IU\cap\{x_1>t\}\bigr)\\
&=\mathcal H^n(\partial_IU).
\end{align*}
The raw path has uniformly nonconcentrating perimeters. Its fixed face is controlled by the boundary measure of $U$, and each moving face has at most the area of an affine hyperplane in any given ball. By $L^1$ continuity and lower semicontinuity of perimeter the bound holds at every parameter. Lemma~\ref{lem:repair} gives admissible paths with height arbitrarily close to this bound, so $W(U)=\mathcal H^n(\partial_IU)$.

If a free boundary minimal hypersurface of finite area existed in $M$, reflection across $\partial M$ would give a nonzero stationary integral varifold of finite mass in $\R^{n+1}$. At any point in its support, the monotonicity formula gives a mass lower bound of order $R^n$ in balls of radius $R$, a contradiction as $R\to\infty$.
\end{example}

\subsection*{Comparison with the earlier width bound}

The earlier result~\cite{Li-I} assumes $10\Per(U)\le W_\partial(U)$ for a connected target with $\overline U\cap\partial M\ne\varnothing$. Here $W_\partial(U)$ counts the area of sweepout slices only inside $U$. On the common class of smooth domains,
\[
W_\partial(U)\le W(U)\le W_\partial(U)+\Per(U).
\]
For the first inequality, each path from $\varnothing$ to $U$ is an ordinary sweepout in the earlier sense, whose width is bounded below by $W_\partial(U)$. For the second, intersect a nested sweepout in general position with $U$. Its moving face costs at most the relative height of that sweepout, and its fixed face costs at most $\Per(U)$. The clipped path has the exact endpoints $\varnothing$ and $U$, with continuity given by the general-position condition. Taking infima gives the stated bound. Thus the earlier width hypothesis implies~\eqref{eq:main-hypothesis}, and the new area bound is at least as strong.

\subsection*{Proof outline}

\paragraph{The target and the min-max level.}
Two auxiliary widths distinguish the path classes. For a target $D$, $\Win(D)$ uses paths from $\varnothing$ to $D$ that stay inside $D$. The ordinary width $\Word(D)$ instead uses paths starting disjoint from $D$ and ending at a filling containing $D$. Proposition~\ref{prop:target} selects a connected component $C$ of $U$ for which
\[
\Delta=\Win(C)-\Per(C)>0,\qquad L=\Word(C)\le W(U).
\]
The direct min-max argument takes place at level $L$. Its good class consists of ordinary paths of $C$ whose endpoints have perimeter at most $L-\Delta/2$. The endpoints may vary across the class. Lemma~\ref{lem:paired-ends} and Corollary~\ref{cor:good-width} show that imposing this endpoint bound preserves the width $L$.

\paragraph{Completing nearly full or nearly empty fillings.}
When $E$ is completed to $E\cup C$, new boundary can appear on $\partial_I C$, and the old boundary inside $C$ disappears. The trace inequality of Lemma~\ref{lem:trace-estimate} compares these two contributions. Proposition~\ref{prop:caps} then gives an admissible path to $E\cup C$ of height at most
\[
\Per(E)+\kappa_q\Vol(C\setminus E)+q,
\]
with $\kappa_q$ depending only on $C$, $g$ and $q>0$. The corresponding path to $E\setminus C$ costs at most $\kappa_q\Vol(E\cap C)+q$ above $\Per(E)$. Fixing $q$ first and then taking the changed volume sufficiently small brings both costs within the positive gap $\Delta$.

\paragraph{Selecting a localized critical slice.}
If all slices of perimeter at least $L$ carried very little area near $\overline C$, the part of a good path that fills most of $C$ would lie strictly below $L$. The endpoint construction and the cap estimates would turn that part into a good path of height below $L$. This proves non-escape at level $L$ (Theorem~\ref{thm:non-escape}). In the subsequent pull-tight, an augmented state $(V,a)$ records both the local varifold limit $V$ and the limiting total perimeter $a$. The almost-minimizing selection uses deformations supported either away from $\overline C$ or inside $N_r(C)$, so that non-escape can be reapplied to the deformed path (Proposition~\ref{prop:selection}).

\paragraph{Regularity and the limit.}
The one-parameter deformation in Section~\ref{ch:index} gives the index bound. Appendix~\ref{app:norm-bridge} passes from almost-minimizing paths of sets to relative cycles, and Section~\ref{ch:regularity} describes the use of free boundary replacement theory in local charts. For each $r>0$ this gives a regular hypersurface meeting $\overline{N_r(C)}$. A local compactness argument as $r\downarrow0$ produces the component meeting $\overline U$ (Section~\ref{ch:proof}). All these min-max steps use the original metric $g$.

\setcounter{tocdepth}{1}
\tableofcontents
\section{Preliminaries}\label{ch:preliminaries}

Throughout the paper $(M^{n+1},g)$ is a connected, complete, noncompact Riemannian manifold with smooth nonempty boundary $\partial M$, and $2\le n\le6$. We write $\intM=M\setminus\partial M$. Open sets, closures and topological boundaries are taken relative to $M$. Distances are measured in the intrinsic length metric $d$ of $(M,g)$, and for $D\subset M$ and $r>0$ we put
\[
N_r(D)=\{x\in M:d(x,\overline D)<r\}.
\]

\subsection{The ambient manifold and smooth domains}

\begin{lemma}\label{lem:hopf-rinow}
Every closed bounded subset of $M$ is compact.
\end{lemma}

\begin{proof}
With its length metric, $M$ is a complete and locally compact length space. The Hopf--Rinow--Cohn-Vossen theorem~\cite[\S2.5.3]{BBI01} shows that its closed balls are compact.
\end{proof}

In particular $\overline{N_r(D)}$ is compact for every bounded $D$ and every $r>0$. No bound on the geometry of $M$ outside such sets is used.

\begin{definition}\label{def:smooth-domain}
A \emph{smooth domain} is a bounded open set $D\subset M$ whose topological boundary $\partial D$ is a compact smooth embedded hypersurface of $M$ with manifold boundary $\partial D\cap\partial M$, meeting $\partial M$ transversally, such that near each point of $\partial D$ the set $D$ lies on exactly one side of $\partial D$. Its \emph{interior face} is $\partial_ID=\partial D\cap\intM$.
\end{definition}

\begin{remark}\label{rmk:cracks}
If $U$ is a bounded open set whose boundary is a compact smooth hypersurface transverse to $\partial M$, but $U$ may lie on both sides of some components of $\partial U$, then $\widehat U=\operatorname{int}_M\overline U$ is a smooth domain. It differs from $U$ by a null set, has the same closure, and satisfies $\partial_I\widehat U\subset\partial_IU$. The widths below depend only on the measure class of the target. Hence Theorem~\ref{thm:main} for $\widehat U$ implies Theorem~\ref{thm:main} for $U$, and we assume from now on that $U$ is a smooth domain.
\end{remark}

\subsection{Caccioppoli sets and relative perimeter}

A \emph{Caccioppoli set} is a measurable set $E\subset M$ of compact closure, considered up to null sets, whose indicator has bounded variation in $\intM$. For a Borel set $B\subset M$ we write
\[
\Per(E;B)=|D\chi_E|(B\cap\intM),\qquad \Per(E)=\Per(E;M),\qquad \mu_E=|D\chi_E|\llcorner\intM ,
\]
where $D\chi_E$ is the distributional derivative in $\intM$. By De Giorgi's theorem, $\mu_E=\mathcal H^n\llcorner(\partial^*E\cap\intM)$, where $\partial^*E$ is the reduced boundary~\cite[Theorem~3.59]{AFP00}. We denote by $|\partial_IE|$ the unoriented multiplicity-one varifold on the Grassmann bundle $G_n(M)$ associated with $\partial^*E\cap\intM$; its weight is $\mu_E$. The part of $\partial^*E$ on $\partial M$ is never counted. Since $E$ has compact closure, its extension by zero across $\partial M$ in a smooth local extension of $M$ also has finite perimeter.

\begin{lemma}\label{lem:lattice}
For Caccioppoli sets $E,F$,
\begin{align}
\Per(E\cap F)+\Per(E\cup F)&\le\Per(E)+\Per(F),\label{eq:submodular}\\
\Per(E\setminus F)+\Per(F\setminus E)&\le\Per(E)+\Per(F),\label{eq:submodular-diff}
\end{align}
and $\mu_{E\cap F}$, $\mu_{E\cup F}$, $\mu_{E\setminus F}$ are each bounded by $\mu_E+\mu_F$. If $C$ is a smooth domain, $S=\partial_IC$, and $a,b\in[0,1]$ are the traces of $\chi_E$ on $S$ from inside and outside $C$, then
\begin{equation}\label{eq:trace-formula}
\begin{aligned}
\Per(E)&=\Per(E;C)+\Per(E;M\setminus\overline C)+\int_S|a-b|\,d\mathcal H^n,\\
\Per(E\setminus C)&=\Per(E;M\setminus\overline C)+\int_Sb\,d\mathcal H^n,\\
\Per(E\cup C)&=\Per(E;M\setminus\overline C)+\int_S(1-b)\,d\mathcal H^n.
\end{aligned}
\end{equation}
\end{lemma}

\begin{proof}
In a chart approximate $\chi_E,\chi_F$ by smooth $u,v$ with values in $[0,1]$, strictly in $BV$. The identities $\nabla(uv)=v\nabla u+u\nabla v$ and $\nabla(u+v-uv)=(1-v)\nabla u+(1-u)\nabla v$ bound $|\nabla(uv)|+|\nabla(u+v-uv)|$ by $|\nabla u|+|\nabla v|$. Lower semicontinuity of total variation, tested with nonnegative weights and summed over a partition of unity, gives~\eqref{eq:submodular} and the measure bounds. Applying them to $E$ and the complement of $F$, which has the same perimeter measure in $\intM$, gives~\eqref{eq:submodular-diff}. Formula~\eqref{eq:trace-formula} is the gluing formula for traces of $BV$ functions across the Lipschitz hypersurface $S$~\cite[Theorem~3.87 and Corollary~3.89]{AFP00}: away from $S$ the derivatives are unchanged, while the jump across $S$ has size $|a-b|$, $b$ or $1-b$. The edge $\partial S\subset\partial M$ is $\mathcal H^n$-null and the face on $\partial M$ is not counted.
\end{proof}

\begin{lemma}\label{lem:order-interval}
Let $B\subset A$ be Caccioppoli sets. The infimum of $\Per(E)$ over Caccioppoli sets $E$ with $B\subset E\subset A$ is attained.
\end{lemma}

\begin{proof}
The admissible sets lie in the compact set $\overline A$ and a minimizing sequence has bounded perimeter. After extension by zero across $\partial M$ the total variation increases by at most the area of a fixed compact piece of $\partial M$. $BV$ compactness gives an $L^1$-limit, which lies between $B$ and $A$, and lower semicontinuity of $\Per$ shows that it is a minimizer.
\end{proof}

\subsection{Paths and widths}

\begin{definition}\label{def:paths}
An \emph{admissible path} is a map $t\mapsto E_t$, $t\in[0,1]$, into Caccioppoli sets such that
\begin{enumerate}[label=\textup{(\alph*)}]
\item all $E_t$ lie in one compact set $K$;
\item $t\mapsto E_t$ is continuous in $L^1(M)$;
\item $t\mapsto|\partial_IE_t|$ is continuous for the weak topology of Radon measures on $G_n(M)$.
\end{enumerate}
Since all varifolds in (c) are supported over $K$, testing with a function equal to one near $K$ shows that $t\mapsto\Per(E_t)$ is continuous, and (c) is continuity in the $\mathbf F$-metric on varifolds over a fixed compact set. The \emph{height} of the path is $\mathcal H(E)=\max_t\Per(E_t)$. The path is \emph{nested} if $E_s\subset E_t$ for $s\le t$. A \emph{raw path} satisfies (a) and (b) and has $\sup_t\Per(E_t)<\infty$. A path \emph{changes only in} $K'$ if every $E_t\triangle E_0$ lies in $K'$. Admissible homotopies are defined in the same way, with the parameter in $[0,1]^2$. Concatenation and reversal of admissible paths with matching endpoints are admissible, and the height of a concatenation is the maximum of the heights.
\end{definition}

\begin{definition}\label{def:widths}
Let $D$ be a Caccioppoli set. We define
\begin{align*}
W(D)&=\inf\{\mathcal H(E):\ E_0=\varnothing,\ E_1=D\},\\
\Win(D)&=\inf\{\mathcal H(E):\ E_0=\varnothing,\ E_1=D,\ E_t\subset D\text{ for all }t\},\\
\Word(D)&=\inf\{\mathcal H(E):\ E_0\cap D=\varnothing,\ D\subset E_1\},
\end{align*}
the infima being taken over admissible paths. Paths in the last class are called \emph{ordinary} for $D$.
\end{definition}

The width in Theorem~\ref{thm:main} is $W(U)$. All three widths are finite by Lemma~\ref{lem:width-comparison} below.

\subsection{Variations, free boundary minimal hypersurfaces and index}

Let $\Xtan$ denote the space of smooth compactly supported vector fields on $M$ that are tangent to $\partial M$ along $\partial M$, and let $\varphi^X_s$ be the flow of $X\in\Xtan$. For an $n$-varifold $V$ on $M$ of locally finite mass and $X\in\Xtan$ we write
\[
\delta V(X)=\int\operatorname{div}_SX\,dV(x,S),\qquad
Q_V(X)=\int\frac{d^2}{ds^2}\Big|_{s=0}J_S\varphi^X_s(x)\,dV(x,S),
\]
where $J_S$ is the Jacobian along the plane $S$. We call $V$ \emph{stationary} if $\delta V(X)=0$ for all $X\in\Xtan$. For stationary $V$, $Q_V$ is a quadratic form on $\Xtan$, and the \emph{index} $\inda(V)$ is the supremum of the dimensions of linear subspaces of $\Xtan$ on which $Q_V$ is negative definite. All integrands have compact support, so these quantities are defined without any assumption on the total mass of $V$.

\begin{definition}\label{def:fbmh}
A \emph{free boundary minimal hypersurface} is a nonempty smooth embedded hypersurface $\Sigma\subset M$, closed as a subset of $M$, with possibly empty manifold boundary $\partial\Sigma\subset\partial M$, such that $\Sigma$ has zero mean curvature at every point and meets $\partial M$ orthogonally along $\partial\Sigma$. It is \emph{almost properly embedded}: points of $\Sigma\setminus\partial\Sigma$ may lie on $\partial M$, where $\Sigma$ touches $\partial M$ from inside $M$. Its index is $\inda(\Sigma)=\inda(|\Sigma|)$.
\end{definition}

A closed embedded hypersurface of the complete manifold $M$ is complete in the induced metric. The varifold $|\Sigma|$ is stationary. If $\Sigma'$ is a connected component of $\Sigma$, then $\mathcal H^n(\Sigma')\le\mathcal H^n(\Sigma)$ and $\inda(\Sigma')\le\inda(\Sigma)$: other components stay at positive distance from each compact piece of $\Sigma'$, so a field on which $Q_{|\Sigma'|}$ is negative can be cut off near the other components without changing $Q$. Thus it suffices to prove Theorem~\ref{thm:main} for a possibly disconnected $\Sigma$, and then to take a component that meets $\overline U$.
\section{Interpolation and monotonization}\label{ch:interpolation}

This section collects the operations on paths used later: joining nearby sets, replacing $L^1$-continuous families by admissible paths, and making paths nested. The estimates are of the usual cut-and-paste type. The one feature that matters later is Lemma~\ref{lem:domination}, in which the error term does not depend on how the perimeter of the input sets is distributed.

\subsection{Nonconcentration and generic slicing}

A family $\mathscr C$ of Caccioppoli sets has \emph{uniformly nonconcentrating perimeters} if
\[
\lim_{r\to0}\ \sup_{E\in\mathscr C,\ x\in M}\mu_E(B_r(x))=0 .
\]

\begin{lemma}\label{lem:nonconcentration}
\begin{enumerate}[label=\textup{(\alph*)}]
\item The slices of an admissible path have uniformly nonconcentrating perimeters.
\item If $\mathscr C$ has uniformly nonconcentrating perimeters and $\nu$ is a finite Radon measure on $M$ without atoms, then so does every family of Caccioppoli sets $E'$, contained in a fixed compact set, such that $\mu_{E'}\le\mu_E+\nu$ for some $E\in\mathscr C$.
\end{enumerate}
In particular, for an admissible path $\{E_t\}$ and fixed Caccioppoli sets $F_1,\dots,F_k$, all families obtained from $\{E_t\}$ by finitely many unions, intersections and differences with the $F_i$ have uniformly nonconcentrating perimeters.
\end{lemma}

\begin{proof}
(a) Otherwise there are $c>0$, $t_j$, $x_j$ in the compact support $K$ of the path and $r_j\to0$ with $\mu_{E_{t_j}}(B_{r_j}(x_j))\ge c$. Pass to $t_j\to t$ and $x_j\to x$. For fixed $r>0$, eventually $B_{r_j}(x_j)\subset\overline B_r(x)$, and upper semicontinuity of weak convergence on the compact set $\overline B_r(x)$ gives $\mu_{E_t}(\overline B_r(x))\ge c$. Letting $r\to0$ gives an atom of the rectifiable measure $\mu_{E_t}$, which is impossible. (b) The same argument shows that $\sup_{x\in K}\nu(B_r(x))\to0$ for a finite measure without atoms. The last assertion follows from (a), (b) and the measure bounds in Lemma~\ref{lem:lattice}, because each $\mu_{F_i}$ is rectifiable and hence has no atoms.
\end{proof}

\begin{lemma}\label{lem:generic-slicing}
Let $\lambda_1,\dots,\lambda_k$ be finite $n$-rectifiable measures in a bounded coordinate chart of dimension $n+1$. There is a linear coordinate $\phi$ such that every level set of $\phi$ has $\lambda_i$-measure zero for all $i$. If $H$ is a Caccioppoli set compactly supported in the chart and $\mu_H$ is among the $\lambda_i$, the slices of $\chi_H$ along $\phi$ have an $L^1$-continuous representative.
\end{lemma}

\begin{proof}
Two distinct affine hyperplanes meet in a set of dimension $n-1$, which has measure zero for an $n$-rectifiable measure. Hence, for each $m\in\N$, at most finitely many parallel or nonparallel hyperplanes have $\lambda_i$-measure at least $1/m$, and only countably many hyperplanes have positive measure. Choose $\phi$ so that its normal avoids their countably many normal directions. In coordinates $(y,s)$ with $s=\phi$, smoothing $\chi_H$ and integrating in $s$ gives, for almost all $a<b$,
\[
\|\chi_H(\cdot,b)-\chi_H(\cdot,a)\|_{L^1(dy)}\le|D_s\chi_H|(\{a<s<b\}).
\]
The right side has no atoms in $s$, so the slices are uniformly Cauchy as the level converges, and they extend continuously to every level.
\end{proof}

\subsection{Interpolation}

\begin{lemma}[Cell interpolation]\label{lem:cell-interpolation}
Let $K\subset M$ be compact and let $\mathscr C$ be a family of Caccioppoli sets contained in $K$ with uniformly nonconcentrating perimeters. For every $q>0$ there is $\delta>0$ such that any $E,F\in\mathscr C$ with $\Vol(E\triangle F)<\delta$ are joined by an admissible path $\{H_s\}$ with $H_0=E$, $H_1=F$,
\begin{equation}\label{eq:cell-interpolation}
E\cap F\subset H_s\subset E\cup F,\qquad \max_s\Per(H_s)\le\max\{\Per(E),\Per(F)\}+q .
\end{equation}
If $E\subset F$ the path can be chosen increasing, if $F\subset E$ decreasing, and in general it is a concatenation of finitely many monotone paths.
\end{lemma}

\begin{proof}
\emph{Boxes.} Cover $K$ by the relative interiors of finitely many coordinate boxes $Q^-_a$, with slightly larger boxes $Q^-_a\Subset Q^+_a$ in the same charts; at $\partial M$ use half-boxes with one face on $\partial M$, which is never counted in the perimeter. By nonconcentration we may take the boxes so small that $\mu_H(Q^+_a)\le q/3$ for all $H\in\mathscr C$, and that every linear coordinate hyperplane meets $Q^+_a$ in $n$-area at most $q/3$. For every movable face $f$ of a box fix an interval of positions of length $\ell_f>0$ between $Q^-_a$ and $Q^+_a$, let $G_f$ bound the norm of the gradient of the corresponding coordinate, and put
\begin{equation}\label{eq:face-constant}
B=\sum_f\frac{2G_f}{\ell_f},\qquad \delta=\frac{q}{3(B+1)} .
\end{equation}

\emph{Cells.} Let $D=E\triangle F$. By the coarea formula, each face can be placed at a position where $\mathcal H^n(D\cap f)\le(2G_f/\ell_f)\Vol(D)$. This excludes at most half of the interval, so we may also require that the traces of $\chi_E,\chi_F$ exist on $f$ and that $\mu_E,\mu_F$ do not charge $f$. The chosen boxes $Q_a$ still cover $K$. Put $C_a=Q_a\setminus\bigcup_{b<a}Q_b$, $p_a=\mu_E(C_a)$ and $r_a=\mu_F(C_a)$, and reorder the cells so that those with $r_a\le p_a$ come first. Replacing $E$ by $F$ on all cells of an initial segment produces a set whose perimeter is
\[
\Per(E)+\sum_{\text{processed}}(r_a-p_a)+J,\qquad J\le B\Vol(D),
\]
where $J$ bounds the area of $D$ on the faces between processed and unprocessed cells. By the ordering, the partial sums first decrease and then increase, so they never exceed $\max\{\Per(E),\Per(F)\}$.

\emph{Moving one cell.} Within the current cell choose a linear coordinate $\phi$ by Lemma~\ref{lem:generic-slicing} for $\mu_E$, $\mu_F$, the cell faces and $\partial M$, and replace $E$ by $F$ on $C_a\cap\{\phi<s\}$ as $s$ increases. The perimeter in the current cell is at most $p_a+r_a\le p_a+q/3$, the moving interface $D\cap C_a\cap\{\phi=s\}$ has area at most $q/3$, and the fixed faces contribute at most $J$. Hence every intermediate set has perimeter at most
\[
\max\{\Per(E),\Per(F)\}+\tfrac{2q}{3}+B\Vol(D)<\max\{\Per(E),\Per(F)\}+q .
\]
Every point of every intermediate set carries the value of $\chi_E$ or of $\chi_F$, which gives the inclusions in~\eqref{eq:cell-interpolation}. If $E\subset F$ only points are added and the path increases; if $F\subset E$ it decreases. In general we first remove $E\setminus F$ from the current cell and then add $F\setminus E$, with the same estimate for each step.

\emph{Continuity.} Since no level of $\phi$ charges $\mu_E$, $\mu_F$, the faces or $\partial M$, the restrictions of $|\partial_IE|$ and $|\partial_IF|$ to the moving half-spaces vary continuously, the moving interface varies continuously by Lemma~\ref{lem:generic-slicing}, and the pieces on fixed faces vary by dominated convergence. This gives weak continuity of the varifolds, and $L^1$-continuity is clear.
\end{proof}

The next lemma is the form in which interpolation enters the cap estimate of Section~\ref{ch:non-escape}. There the old set $E$ is arbitrary, and its perimeter may concentrate. The point is that the old perimeter is counted only once.

\begin{lemma}[Domination interpolation]\label{lem:domination}
Let $K'\subset M$ be compact, let $\nu$ be a finite Radon measure on $M$ without atoms, and let $e>0$. There is $B=B(K',\nu,e)<\infty$ with the following property. If $E,F$ are Caccioppoli sets with $E\subset F$ or $F\subset E$, $E\triangle F\subset K'$, and
\begin{equation}\label{eq:domination}
\mu_F\le\mu_E+\nu ,
\end{equation}
then there is a monotone admissible path from $E$ to $F$, changing only in $E\triangle F$, of height at most
\[
\max\{\Per(E),\Per(F)\}+2e+B\Vol(E\triangle F).
\]
\end{lemma}

\begin{proof}
Choose boxes as in the proof of Lemma~\ref{lem:cell-interpolation}, covering only $K'$, with $\nu(Q^+_a)\le e$ and with all hyperplane sections of $Q^+_a$ of area at most $e$; let $B$ be the constant~\eqref{eq:face-constant} of this box system. It depends on $K'$, $\nu$ and $e$ only. Let $Q$ be the union of the boxes. Since $E=F$ near the outer faces of $Q$, switching labels creates no interface there, and $R=\mu_E(M\setminus\overline Q)=\mu_F(M\setminus\overline Q)$ is a common summand in all estimates. Run the construction of Lemma~\ref{lem:cell-interpolation}. In the current cell the old part and the new part are disjoint, so~\eqref{eq:domination} gives
\[
\mu_E(\text{old part})+\mu_F(\text{new part})\le\mu_E(C_a)+\nu(C_a)\le p_a+e .
\]
This replaces the use of nonconcentration of $\mu_E$ and $\mu_F$. The remaining estimates are unchanged.
\end{proof}

\begin{lemma}[Repair of raw paths]\label{lem:repair}
Let $\{H_t\}$ be a raw path with uniformly nonconcentrating perimeters and $\sup_t\Per(H_t)\le H$. For every $q>0$ there is an admissible path with the same endpoints and height at most $H+q$. If the raw path is nested, the admissible path can be chosen nested. If all $H_t$ lie in a set $D$, or all contain a set $D'$, so do all sets of the admissible path.
\end{lemma}

\begin{proof}
Let $\delta$ be given by Lemma~\ref{lem:cell-interpolation} for the family $\{H_t\}$ and the error $q$. By uniform $L^1$-continuity there is a partition $0=t_0<\dots<t_N=1$ with $\Vol(H_{t_i}\triangle H_{t_{i+1}})<\delta$. Join consecutive samples by Lemma~\ref{lem:cell-interpolation} and concatenate. For a nested raw path the samples are ordered and the joins are monotone. The inclusions in~\eqref{eq:cell-interpolation} give the last assertion.
\end{proof}

\subsection{Monotonization}

\begin{lemma}[Nested splicing]\label{lem:splicing}
Let $\{A_t\}$ and $\{B_t\}$ be nested admissible paths of height at most $H$ with $B_0\subset A_1$. For every $q>0$ there is a nested admissible path of height at most $H+q$ whose initial set is contained in $A_0$, whose terminal set contains $B_1$, and whose sets lie in $A_1\cup B_1$.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:order-interval} choose $E$ minimizing $\Per$ among sets with $B_0\subset E\subset A_1$. The sets $A_t\cup E$ and $B_t\cap E$ lie in the same order interval, so~\eqref{eq:submodular} gives
\[
\Per(A_t\cap E)\le\Per(A_t),\qquad \Per(B_t\cup E)\le\Per(B_t).
\]
The raw paths $\{A_t\cap E\}$ from $A_0\cap E$ to $E$ and $\{B_t\cup E\}$ from $E$ to $B_1\cup E$ are nested and have uniformly nonconcentrating perimeters by Lemma~\ref{lem:nonconcentration}. Repair both with error $q$ by Lemma~\ref{lem:repair} and concatenate.
\end{proof}

\begin{proposition}[Monotonization]\label{prop:monotonization}
Let $\{\Omega_t\}$ be an admissible path of height $H$. For every $q>0$ there is a nested admissible path $\{\Xi_t\}$ of height at most $H+q$ such that
\[
\Xi_0\subset\Omega_0,\qquad \Omega_1\subset\Xi_1 ,
\]
and all $\Xi_t$ lie in the union of finitely many sets $\Omega_t$. In particular, if $\Omega_0=\varnothing$, $\Omega_1=D$ and $\Omega_t\subset D$ for all $t$, then $\{\Xi_t\}$ is a nested path from $\varnothing$ to $D$ inside $D$.
\end{proposition}

\begin{proof}
Apply Lemma~\ref{lem:cell-interpolation} with error $q/2$ to finitely many samples of the path. This gives a concatenation of $N$ monotone pieces of height at most $H+q/2$, all contained in the union of the samples. Replace every decreasing piece by the constant path at its terminal set, and discard constant pieces. The remaining increasing pieces run from $A^i_0$ to $A^i_1$ with $A^{i+1}_0\subset A^i_1$, the first initial set is contained in $\Omega_0$, and $\Omega_1$ is contained in the last terminal set. Splice the pieces successively by Lemma~\ref{lem:splicing} with errors $q/(4N)$. After each splice the initial set can only shrink, the terminal set contains the previous terminal sets, and the next splicing condition persists. The final height is at most $H+q/2+q/4<H+q$. Every comparison set in Lemma~\ref{lem:splicing} lies in an existing terminal set, so no new support is created. In the inside case all sets stay in $D$, the initial set is empty and the terminal set equals $D$.
\end{proof}
\section{Sharp non-escape}\label{ch:non-escape}

This section is the heart of the paper. We choose a connected component $C$ of $U$ and a class $\good$ of sweepouts of $C$ with width $L\le W(U)$, and we show that every sweepout in $\good$ has a slice of perimeter at least $L$ with area at least $\eta$ in $\overline C$, for a constant $\eta>0$ depending only on $C$ and $g$ (Theorem~\ref{thm:non-escape}).

\subsection{The target and the level}

\begin{lemma}\label{lem:width-comparison}
For every Caccioppoli set $D$,
\[
\Per(D)\le\Win(D),\qquad \Word(D)\le W(D)\le\Win(D)\le\Word(D)+\Per(D)<\infty .
\]
\end{lemma}

\begin{proof}
An inside path ends at $D$, which gives the first inequality. A path from $\varnothing$ to $D$ is ordinary for $D$, and an inside path is a path from $\varnothing$ to $D$, which gives the next two. Lemma~\ref{lem:domination} with $E=\varnothing$, $F=D$ and $\nu=\mu_D$ gives an increasing path from $\varnothing$ to $D$ inside $D$ of finite height, so $\Win(D)<\infty$. Finally, let $\{E_t\}$ be an ordinary path for $D$ of height $H$. The raw path $\{E_t\cap D\}$ runs from $\varnothing$ to $D$ inside $D$, has $\Per(E_t\cap D)\le H+\Per(D)$ by~\eqref{eq:submodular}, and has uniformly nonconcentrating perimeters by Lemma~\ref{lem:nonconcentration}. Lemma~\ref{lem:repair} gives $\Win(D)\le H+\Per(D)+q$ for every $q>0$.
\end{proof}

\begin{lemma}\label{lem:components}
Let $U$ be a smooth domain. Its connected components $C_1,\dots,C_N$ are finitely many smooth domains with pairwise disjoint closures, $\Per(U)=\sum_i\Per(C_i)$, and $\Win(C_i)\le\Win(U)$ for every $i$.
\end{lemma}

\begin{proof}
A component of $U$ with empty boundary would be open and closed in the connected noncompact $M$, and bounded, which is impossible. Near a point of $\partial U$, $U$ is one side of $\partial U$, which lies in a single component of $U$; hence each component of the compact hypersurface $\partial U$ bounds exactly one component of $U$, and each component of $U$ is bounded by at least one of them. So there are finitely many components. If two closures met at a point of $\partial U$, both components would contain the one side of $\partial U$ at that point. Thus the closures are disjoint compact sets at positive distance, and their reduced boundaries are disjoint.

Let $\{E_t\}$ be an inside path of $U$, and let $\theta_i$ be a smooth function equal to one near $\overline C_i$ and to zero near the other closures. Then $|\partial_I(E_t\cap C_i)|=\theta_i|\partial_IE_t|$, so $\{E_t\cap C_i\}$ is an admissible inside path of $C_i$, with $\Per(E_t\cap C_i)\le\Per(E_t)$.
\end{proof}

\begin{proposition}\label{prop:target}
Let $U$ be a smooth domain with $\mathcal H^n(\partial_IU)<W(U)$. There is a connected component $C$ of $U$ such that
\begin{equation}\label{eq:target}
A:=\Per(C)<I:=\Win(C),\qquad L:=\Word(C)\le\min\{W(U),I\},\qquad 0<\Delta:=I-A\le L .
\end{equation}
\end{proposition}

\begin{proof}
Let $C_1,\dots,C_N$ be the components of $U$. By Lemmas~\ref{lem:width-comparison} and~\ref{lem:components},
\[
\Win(U)\ge W(U)>\mathcal H^n(\partial_IU)\ge\Per(U)=\sum_i\Per(C_i),
\]
and $\Win(C_i)\ge\Per(C_i)$. Suppose $\Win(C_i)=\Per(C_i)$ for all $i$. For $q>0$ choose inside paths $\{E^i_t\}$ of $C_i$ of height at most $\Per(C_i)+q$, and run them one after another, keeping the components already swept: on the $i$-th piece use $\bigcup_{j<i}C_j\cup E^i_t$. The closures are disjoint, so the varifolds of these sets are the sums of the varifolds of the pieces, and the concatenation is an inside path of $U$ of height at most $\sum_i\Per(C_i)+q$. Letting $q\to0$ contradicts the display. Hence some component $C$ satisfies $\Win(C)>\Per(C)$.

A path from $\varnothing$ to $U$ starts disjoint from $C$ and ends containing $C$, so $\Word(C)\le W(U)$. Inside paths of $C$ are ordinary, so $\Word(C)\le\Win(C)$. Finally $\Delta\le L$ is the last inequality of Lemma~\ref{lem:width-comparison}.
\end{proof}

\begin{notation}\label{not:target}
From now on we fix $C$, $A$, $I$, $L$ and $\Delta$ as in Proposition~\ref{prop:target}, and we put
\[
S=\partial_IC,\qquad b=L-\Delta/2 .
\]
Then $0<\Delta/2\le b<L$.
\end{notation}

\subsection{Endpoint caps with volume control}

Cutting a set $E$ along $S$ creates the part of $S$ on which the traces of $E$ do not jump; its area can be as large as $\mathcal H^n(S)$. The following estimate shows that, up to an arbitrarily small error, this new area is paid for by the perimeter of $E$ inside $C$, which is removed at the same time.

\begin{lemma}\label{lem:trace-estimate}
For every $e>0$ there is $D_e<\infty$ such that for every Caccioppoli set $E$, with inner trace $a$ of $\chi_E$ on $S$,
\begin{equation}\label{eq:trace-estimate}
\int_Sa\,d\mathcal H^n\le\Per(E;C)+D_e\Vol(E\cap C)+e .
\end{equation}
\end{lemma}

\begin{proof}
The edge $\partial S=S\cap\partial M$ is $\mathcal H^n$-null, so there is a closed strip $J_e\subset\overline S$ around it with $\mathcal H^n(J_e)<e$. Extend the outward unit normal $\nu_C$ of $S$ to a unit vector field near $\overline S$, and multiply it by a cutoff that vanishes near $\partial M$, takes values in $[0,1]$, and equals one on $S\setminus J_e$. The result is a smooth compactly supported field $Y$ vanishing near $\partial M$, with $|Y|\le1$, $Y\cdot\nu_C=1$ on $S\setminus J_e$ and $0\le Y\cdot\nu_C\le1$ on $S$. Put $D_e=\sup_C|\operatorname{div}Y|$. The Gauss--Green formula for the $BV$ function $\chi_E$ on the Lipschitz domain $C$, on whose face in $\partial M$ the field $Y$ vanishes, gives
\[
\int_Sa\,(Y\cdot\nu_C)\,d\mathcal H^n=\int_C\chi_E\operatorname{div}Y+\int_CY\cdot dD\chi_E\le D_e\Vol(E\cap C)+\Per(E;C).
\]
The integral of $a$ over $J_e$ is at most $e$, which proves~\eqref{eq:trace-estimate}.
\end{proof}

\begin{proposition}[Caps]\label{prop:caps}
For every $q>0$ there is $\kappa_q<\infty$, depending only on $C$, $g$ and $q$, such that every Caccioppoli set $E$ admits
\begin{enumerate}[label=\textup{(\alph*)}]
\item a decreasing admissible path from $E$ to $E\setminus C$, changing only in $E\cap C$, of height at most $\Per(E)+\kappa_q\Vol(E\cap C)+q$;
\item an increasing admissible path from $E$ to $E\cup C$, changing only in $C\setminus E$, of height at most $\Per(E)+\kappa_q\Vol(C\setminus E)+q$.
\end{enumerate}
\end{proposition}

\begin{proof}
Let $e=q/4$, and let $a,b$ be the inner and outer traces of $\chi_E$ on $S$. By~\eqref{eq:trace-formula}, $b-|a-b|\le a$ and Lemma~\ref{lem:trace-estimate},
\[
\Per(E\setminus C)-\Per(E)\le\int_Sa\,d\mathcal H^n-\Per(E;C)\le D_e\Vol(E\cap C)+e .
\]
Similarly $(1-b)-|a-b|\le1-a$, and $1-a$ is the inner trace of $\chi_{C\setminus E}$, whose perimeter in $C$ equals $\Per(E;C)$. Lemma~\ref{lem:trace-estimate} applied to $C\setminus E$ gives
\[
\Per(E\cup C)-\Per(E)\le D_e\Vol(C\setminus E)+e .
\]
For $F=E\setminus C$ or $F=E\cup C$, Lemma~\ref{lem:lattice} gives $\mu_F\le\mu_E+\mathcal H^n\llcorner S$, and $E\triangle F\subset\overline C$. Lemma~\ref{lem:domination} with $K'=\overline C$, $\nu=\mathcal H^n\llcorner S$ and error $e$ gives a monotone path of height at most
\[
\Per(E)+(D_e+B)\Vol(E\triangle F)+3e .
\]
Thus $\kappa_q=D_{q/4}+B(\overline C,\mathcal H^n\llcorner S,q/4)$ works.
\end{proof}

\begin{remark}
The constant $\kappa_q$ may blow up as $q\to0$. This causes no difficulty: $q$ is fixed in~\eqref{eq:constants} before the volume threshold $v_0$ is chosen.
\end{remark}

\subsection{Paired ends and the good class}

\begin{lemma}[Paired ends]\label{lem:paired-ends}
Let $D$ be a Caccioppoli set and $\{\Omega_t\}$ a nested ordinary path for $D$ of height $H$. There are Caccioppoli sets $E_-\subset E_+$ with
\[
\Omega_0\subset E_-\subset\Omega_1\setminus D,\qquad \Omega_0\cup D\subset E_+\subset\Omega_1,
\]
\begin{equation}\label{eq:paired-ends}
\Per(E_-),\ \Per(E_+)\le H+\Per(D)-\Win(D),
\end{equation}
and, for every $q>0$, a nested admissible path from $E_-$ to $E_+$ of height at most $H+q$.
\end{lemma}

\begin{proof}
The raw paths $\{\Omega_t\cap D\}$ and $\{D\setminus\Omega_{1-t}\}$ run from $\varnothing$ to $D$ inside $D$, because $\Omega_0\cap D=\varnothing$ and $D\subset\Omega_1$. By Lemmas~\ref{lem:nonconcentration} and~\ref{lem:repair}, for every $\epsilon>0$ there are parameters $t,t'$ with
\[
\Per(\Omega_t\cap D)\ge\Win(D)-\epsilon,\qquad \Per(D\setminus\Omega_{t'})\ge\Win(D)-\epsilon .
\]
Let $m_-$ and $m_+$ be the minima of $\Per$ over the order intervals
\[
\mathcal A_-=\{E:\Omega_0\subset E\subset\Omega_1\setminus D\},\qquad
\mathcal A_+=\{F:\Omega_0\cup D\subset F\subset\Omega_1\},
\]
which exist by Lemma~\ref{lem:order-interval}. Since the path is nested, $\Omega_{t'}\setminus D\in\mathcal A_-$ and $\Omega_t\cup D\in\mathcal A_+$. By~\eqref{eq:submodular-diff} and~\eqref{eq:submodular},
\[
m_-\le\Per(\Omega_{t'})+\Per(D)-\Per(D\setminus\Omega_{t'}),\qquad m_+\le\Per(\Omega_t)+\Per(D)-\Per(\Omega_t\cap D),
\]
so $m_\pm\le H+\Per(D)-\Win(D)+\epsilon$ for every $\epsilon>0$. If $E\in\mathcal A_-$ and $F\in\mathcal A_+$ are minimizers, then $E\cap F\in\mathcal A_-$ and $E\cup F\in\mathcal A_+$, and~\eqref{eq:submodular} forces $\Per(E\cap F)=m_-$ and $\Per(E\cup F)=m_+$. Put $E_-=E\cap F\subset E_+=E\cup F$.

Since $\Omega_t\cup E_+\in\mathcal A_+$, \eqref{eq:submodular} gives $\Per(\Omega_t\cap E_+)\le\Per(\Omega_t)$. Since $(\Omega_t\cap E_+)\cap E_-\in\mathcal A_-$, it also gives $\Per((\Omega_t\cap E_+)\cup E_-)\le\Per(\Omega_t\cap E_+)$. The raw path $\{(\Omega_t\cap E_+)\cup E_-\}$ is nested, runs from $E_-$ to $E_+$, has height at most $H$ and uniformly nonconcentrating perimeters. Lemma~\ref{lem:repair} completes the proof.
\end{proof}

\begin{definition}\label{def:good-class}
A \emph{good path} is an ordinary path for $C$ whose endpoints satisfy $\Per(E_0),\Per(E_1)\le b$. We write $\good$ for the set of good paths. Different good paths may have different endpoints.
\end{definition}

\begin{corollary}\label{cor:good-width}
The class $\good$ is nonempty, and $\inf\{\mathcal H(E):E\in\good\}=L$.
\end{corollary}

\begin{proof}
Every good path is ordinary, so its height is at least $L$. Let $0<r<\Delta/4$. Take an ordinary path of height at most $L+r/3$ and monotonize it with error $r/3$ by Proposition~\ref{prop:monotonization}; the new initial set is still disjoint from $C$ and the new terminal set still contains $C$. Lemma~\ref{lem:paired-ends} with $D=C$ gives endpoints of perimeter at most $L+2r/3+A-I=L-\Delta+2r/3<b$ joined by a nested ordinary path of height at most $L+r$. It is good. Let $r\to0$.
\end{proof}

\subsection{The non-escape theorem}

\begin{lemma}\label{lem:mixed-phase}
For $0<v_0<\Vol(C)/2$,
\[
m(v_0)=\inf\bigl\{\Per(E;C):E\subset C,\ v_0\le\Vol(E)\le\Vol(C)-v_0\bigr\}>0 .
\]
\end{lemma}

\begin{proof}
If the infimum were zero, there would be such sets $E_j$ with $\Per(E_j;C)\to0$. Their extensions by zero have total variation bounded by $\Per(E_j;C)$ plus the area of the Lipschitz boundary of $C$, so a subsequence converges in $L^1(C)$ to an indicator $\chi_E$ with $v_0\le\Vol(E)\le\Vol(C)-v_0$ and $D\chi_E=0$ in $C\cap\intM$. The set $C\cap\intM$ is connected, because $C$ is connected and each boundary half-chart has connected interior. Hence $\chi_E$ is constant, a contradiction.
\end{proof}

We fix the constants
\begin{equation}\label{eq:constants}
\begin{gathered}
q_0=\frac{\Delta}{64},\qquad \kappa=\kappa_{q_0},\qquad v_0=\min\Bigl\{\frac{\Vol(C)}8,\frac{\Delta}{128(\kappa+1)}\Bigr\},\\
\eta=\min\Bigl\{\frac{\Delta}{64},\frac{m(v_0)}4\Bigr\},\qquad p=q_0+2\kappa v_0 .
\end{gathered}
\end{equation}
They depend only on $C$ and $g$, and satisfy
\begin{equation}\label{eq:constants-inequalities}
2\kappa v_0\le\frac{\Delta}{64},\qquad p\le\frac{\Delta}{32},\qquad 2\eta+p\le\frac{\Delta}{16} .
\end{equation}

\begin{lemma}[A subcritical transition interval]\label{lem:low-core}
Let $\chi\in C_c(M;[0,1])$ with $\chi=1$ on $\overline C$, let $\{\Omega_t\}\in\good$, and put
\[
f(t)=\int\chi\,d\mu_{\Omega_t},\qquad v(t)=\Vol(\Omega_t\cap C).
\]
If no $t$ satisfies $\Per(\Omega_t)\ge L$ and $f(t)\ge\eta$, then there are $0\le a<c\le1$ and $d>0$ such that
\[
\max_{t\in[a,c]}\Per(\Omega_t)=L-d,
\]
and the set $D=C\cap(\Omega_c\setminus\Omega_a)$ satisfies
\begin{equation}\label{eq:low-core}
\Vol(C\setminus D)\le2v_0,\qquad \Per(D)\le A+2\eta .
\end{equation}
\end{lemma}

\begin{proof}
Both $f$ and $v$ are continuous. Since $\chi=1$ on $C$, $f(t)\ge\Per(\Omega_t;C)$. If $f(t)\le\eta<m(v_0)$, Lemma~\ref{lem:mixed-phase} gives $v(t)<v_0$ or $v(t)>\Vol(C)-v_0$. Consider the disjoint compact sets
\[
Z_0=\{t:f(t)\le\eta,\ v(t)\le v_0\}\cup\{0\},\qquad Z_1=\{t:f(t)\le\eta,\ v(t)\ge\Vol(C)-v_0\}\cup\{1\};
\]
they are disjoint because $v(0)=0$ and $v(1)=\Vol(C)$. Let $c=\min Z_1$ and $a=\max(Z_0\cap[0,c])$, so that $a<c$ and $(a,c)$ meets neither set. Hence $f>\eta$ on $(a,c)$. If $a>0$, then $f(a)=\eta$: otherwise $f<\eta$ near $a$, so $v<v_0$ near $a$ by the dichotomy and continuity, and points slightly to the right of $a$ would lie in $Z_0$. Likewise $f(c)=\eta$ if $c<1$. By assumption, $\Per(\Omega_t)<L$ for every $t\in[a,c]$ with $f(t)\ge\eta$, which covers $(a,c)$ and the endpoints $a>0$ and $c<1$; an endpoint equal to $0$ or $1$ has perimeter at most $b<L$. Continuity gives $d>0$.

The set $C\setminus D$ is $(C\cap\Omega_a)\cup(C\setminus\Omega_c)$, of volume at most $v(a)+\Vol(C)-v(c)\le2v_0$. By Lemma~\ref{lem:lattice}, the perimeter measure of $D$ is bounded by $\mu_{\Omega_a}+\mu_{\Omega_c}$ in $C$ and by $\mathcal H^n\llcorner S$ on $S$, and vanishes outside $\overline C$. Thus $\Per(D)\le A+\Per(\Omega_a;C)+\Per(\Omega_c;C)$. At an endpoint in $(0,1)$ the corresponding term is at most $f=\eta$; it vanishes at $a=0$ because $\Omega_0\cap C=\varnothing$, and at $c=1$ because $C\subset\Omega_1$.
\end{proof}

\begin{theorem}[Sharp non-escape]\label{thm:non-escape}
Let $\chi\in C_c(M;[0,1])$ with $\chi=1$ on $\overline C$. Every good path $\{\Omega_t\}$ has a parameter $t$ with
\[
\Per(\Omega_t)\ge L\qquad\text{and}\qquad\int\chi\,d\mu_{\Omega_t}\ge\eta ,
\]
where $\eta>0$ is the constant~\eqref{eq:constants}, which does not depend on $\chi$.
\end{theorem}

\begin{figure}[tbp]
\centering
\begin{tikzpicture}[xscale=9,yscale=3.2]
  \fill[fillC] (0.30,0) rectangle (0.66,1.25);
  \draw[->] (0,0) -- (1.05,0) node[right] {$t$};
  \draw[->] (0,0) -- (0,1.35) node[above] {$\Per(\Omega_t)$};
  \draw[dashed] (0,1.0) -- (1.0,1.0) node[right] {$L$};
  \draw[dashed] (0,0.55) -- (1.0,0.55) node[right] {$b$};
  \draw[dotted] (0.30,0.86) -- (0.66,0.86);
  \node[left] at (0,0.86) {$L-d$};
  \draw[thick,bindA] plot[smooth] coordinates {(0,0.25) (0.08,0.7) (0.15,1.18) (0.22,0.95) (0.30,0.62) (0.38,0.80) (0.46,0.86) (0.55,0.74) (0.66,0.66) (0.74,1.12) (0.83,1.2) (0.92,0.8) (1.0,0.45)};
  \draw (0.30,0) -- (0.30,-0.04) node[below] {$a$};
  \draw (0.66,0) -- (0.66,-0.04) node[below] {$c$};
  \node[font=\small,align=center] at (0.48,0.25) {$C$ goes from almost\\ empty to almost full};
  \node[font=\small,bindA] at (0.15,1.28) {far from $\overline C$};
  \node[font=\small,bindA] at (0.83,1.30) {far from $\overline C$};
\end{tikzpicture}
\caption{The subcritical interval $[a,c]$ in Lemma~\ref{lem:low-core}. If all slices of perimeter at least $L$ carry little area near $\overline C$, the filling of $C$ from nearly empty to nearly full takes place below $L$. The endpoint construction extends this interval to a good path of height below $L$.}
\label{fig:low-core}
\end{figure}

\begin{proof}
Suppose not, and let $a<c$, $d$ and $D$ be given by Lemma~\ref{lem:low-core} (Figure~\ref{fig:low-core}).

\emph{Step 1: $\Win(D)\ge I$.} Since $D\subset C$, Proposition~\ref{prop:caps}(b) applied to $D$ gives an increasing path from $D$ to $C$ inside $C$ of height at most
\[
\Per(D)+\kappa\Vol(C\setminus D)+q_0\le A+2\eta+p\le A+\frac{\Delta}{16}<A+\Delta=I ,
\]
by~\eqref{eq:low-core} and~\eqref{eq:constants-inequalities}. Concatenating inside paths of $D$ with this cap gives inside paths of $C$. Hence $I\le\max\{\Win(D),A+\Delta/16\}$, and therefore $\Win(D)\ge I$.

\emph{Step 2: the core is ordinary for $D$.} Apply Proposition~\ref{prop:monotonization} to the restriction of the path to $[a,c]$ with error $d/8$. The resulting nested path $\{\Xi_t\}$ has height at most $L-7d/8$, and $\Xi_0\subset\Omega_a$, $\Omega_c\subset\Xi_1$. Since $D\cap\Omega_a=\varnothing$ and $D\subset\Omega_c$, it is ordinary for $D$.

\emph{Step 3: paired ends.} Lemma~\ref{lem:paired-ends} gives $E_-\subset E_+$, with $E_-\cap D=\varnothing$ and $D\subset E_+$, joined by a nested path of height at most $L-3d/4$, and by Step~1 and~\eqref{eq:low-core}
\[
\Per(E_\pm)\le L-\frac{7d}8+\Per(D)-\Win(D)\le L-\frac{7d}8-\Delta+2\eta .
\]

\emph{Step 4: caps.} Since $E_-\cap C\subset C\setminus D$ and $C\setminus E_+\subset C\setminus D$, both volumes are at most $2v_0$. Proposition~\ref{prop:caps} with $q=q_0$ gives a decreasing path from $E_-$ to $E_-\setminus C$ and an increasing path from $E_+$ to $E_+\cup C$, both of height at most
\[
L-\frac{7d}8-\Delta+2\eta+p\le L-\frac{7d}8-\frac{15\Delta}{16}<L-\frac{\Delta}2=b .
\]

\emph{Step 5: contradiction.} Traverse the first cap backwards, then the path from $E_-$ to $E_+$, then the second cap. The result starts at $E_-\setminus C$, which is disjoint from $C$, ends at $E_+\cup C$, which contains $C$, has endpoint perimeters below $b$, and has height at most $\max\{L-3d/4,b\}<L$. It is a good path below $L$, contradicting Corollary~\ref{cor:good-width}.
\end{proof}

\begin{corollary}\label{cor:closed-non-escape}
Every good path $\{E_t\}$ has a parameter $t$ with $\Per(E_t)\ge L$ and $\mu_{E_t}(\overline C)\ge\eta$.
\end{corollary}

\begin{proof}
Choose $\chi_j\in C_c(M;[0,1])$ equal to one on $\overline C$ and supported in $N_{1/j}(C)$, and let $t_j$ be given by Theorem~\ref{thm:non-escape}. Pass to $t_j\to t$. For fixed $r>0$ the set $K_r=\{x:d(x,\overline C)\le r\}$ is compact by Lemma~\ref{lem:hopf-rinow}, and eventually $\mu_{E_{t_j}}(K_r)\ge\eta$. Upper semicontinuity of weak convergence on compact sets gives $\mu_{E_t}(K_r)\ge\eta$, and letting $r\to0$ gives $\mu_{E_t}(\overline C)\ge\eta$. Continuity of the perimeter gives $\Per(E_t)\ge L$.
\end{proof}

\begin{remark}
In~\cite[\S6]{Li-I}, as in~\cite[\S7]{CL20}, the sets that almost miss or almost fill $U$ are pushed off or over $U$ at the cost of the full area of $\partial_IU$. With that cost the argument closes only if the width exceeds a large multiple of $\mathbf M(\partial_IU)$. Proposition~\ref{prop:caps} replaces this cost by $\kappa_{q_0}$ times a small volume, and Lemma~\ref{lem:paired-ends} with Step~1 supplies the strict gap $\Delta$ that absorbs the remaining errors.
\end{remark}
\section{Min-max in the good class}\label{ch:min-max}

We now run the min-max construction in the class $\good$ of Definition~\ref{def:good-class}, keeping the notation of Notation~\ref{not:target}. Since the paths have compact supports that need not be uniform along a minimizing sequence, area may escape to infinity, and we keep track of the lost area explicitly.

\subsection{Relative boundaries and mass-continuous paths}

All currents have coefficients in $\Z_2$. For a Caccioppoli set $E$ let $T_E$ be the canonical representative of the relative boundary of $E$, namely the mod $2$ boundary of $\llrr E$ restricted to $\intM$, regarded as a relative cycle in $\fcy_n(M,\partial M;\Z_2)$~\cite[\S3]{LZ17}\cite[\S3.1]{GLWZ20}. It has no mass on $\partial M$, and
\begin{equation}\label{eq:relative-boundary}
\mathbf M(T_E)=\Per(E),\qquad T_{E\triangle F}=T_E+T_F,\qquad \dmass(E,F):=\Per(E\triangle F)=\mathbf M(T_E-T_F).
\end{equation}
Common pieces of $\partial^*E$ and $\partial^*F$ cancel, so
\begin{equation}\label{eq:mass-controls-F}
|\Per(E)-\Per(F)|\le\dmass(E,F),\qquad \bigl\||\partial_IE|-|\partial_IF|\bigr\|_{\mathrm{TV}}\le\dmass(E,F).
\end{equation}
An admissible path is \emph{mass-continuous} if it is continuous for $\dmass$. Admissible paths need not be mass-continuous; the following preparation is proved in Appendix~\ref{app:mass}.

\begin{proposition}[Mass preparation]\label{prop:mass-preparation}
Let $\{E_t\}$ be an admissible path of height $H$, contained in a compact set $K$. For all $\epsilon,\xi>0$ there is a mass-continuous admissible path $\{\widetilde E_t\}$ with the same endpoints, contained in $K$, of height at most $H+\epsilon$, such that for all $t$
\[
\Vol(\widetilde E_t\triangle E_t)+\bigl|\Per(\widetilde E_t)-\Per(E_t)\bigr|+\mathbf F_K\bigl(|\partial_I\widetilde E_t|,|\partial_IE_t|\bigr)<\xi ,
\]
where $\mathbf F_K$ is the varifold $\mathbf F$-metric on varifolds supported over $K$.
\end{proposition}

\subsection{Augmented states and pull-tight}

Fix $\Lambda=L+2$. An \emph{augmented state} is a pair $(V,a)$ of a nonnegative $n$-varifold $V$ on $M$ and a number $a\ge|V|(M)$. The number $a$ records the total perimeter, including the part lost at infinity. Let
\[
\aug=\{(V,a):|V|(M)\le a\le\Lambda\},
\]
with the local weak topology on $V$ and the usual topology on $a$. Choose a countable family of Lipschitz functions $\{f_i\}\subset C_c(G_n(M))$ which is dense in $C_c(G_n(K))$ for every compact $K\subset M$, and put
\[
d\bigl((V,a),(W,c)\bigr)=|a-c|+\sum_i2^{-i}\frac{|\int f_i\,d(V-W)|}{1+|\int f_i\,d(V-W)|}.
\]
A Caccioppoli set $E$ defines the state $s(E)=(|\partial_IE|,\Per(E))$. We call $E(V,a)=a$ the \emph{energy}.

\begin{lemma}\label{lem:augmented}
The space $\aug$ with the metric $d$ is compact. For a compactly supported diffeomorphism $F$ of $M$ preserving $\partial M$, the action
\[
F\cdot(V,a)=\Bigl(F_\#V,\ a+\int\bigl(J_SF(x)-1\bigr)\,dV(x,S)\Bigr)
\]
is continuous, preserves the defect $a-|V|(M)$, and satisfies $F\cdot s(E)=s(F(E))$. For $X_1,\dots,X_k\in\Xtan$ let $F_v$ be the time-one flow of $\sum_iv_iX_i$. Then $v\mapsto E(F_v\cdot(V,a))$ is smooth, its derivatives of order at most two depend continuously on $(V,a)$, and its Hessian at $v=0$ is $Q_V(\sum_iv_iX_i)$.
\end{lemma}

\begin{proof}
Bounded sets of nonnegative Radon measures on the locally compact, second countable space $G_n(M)$ are sequentially compact for local weak convergence, and lower semicontinuity of mass on open sets gives $|V|(M)\le\liminf|V_j|(M)\le\lim a_j$. All integrands in the action and in its derivatives are continuous with compact support, which gives the continuity statements. The formula for $s(F(E))$ is the area formula, and no area on $\partial M$ appears because $F$ preserves $\partial M$.
\end{proof}

For a sequence $S=\{E^j\}$ of good paths with $\mathcal H(E^j)\to L$, its \emph{critical set} $\crit(S)$ is the set of limits $(V,L)$ of states $s(E^{j_k}_{t_k})$ with $j_k\to\infty$. It is a compact subset of $\aug$. Let
\[
\statL=\{(V,L)\in\aug: V\text{ is stationary}\},
\]
which is compact by continuity of first variations, and contains $(0,L)$.

\begin{proposition}[Pull-tight]\label{prop:pull-tight}
Every sequence $S\subset\good$ with $\mathcal H(E^j)\to L$ has a subsequence that can be deformed, with all endpoints fixed and without increasing any perimeter, into a sequence $S'\subset\good$ with $\mathcal H\to L$ and $\crit(S')\subset\crit(S)\cap\statL$.
\end{proposition}

\begin{proof}
Let $K$ be a compact subset of $\{a=L\}\setminus\statL$ and $d_*>0$. For each state in $K$ choose $X\in\Xtan$ with negative first variation. By compactness there are finitely many states $s_i\in K$, fields $X_i$, numbers $c_i>0$ and radii $r_i<\Delta/32$ such that the balls $B_{r_i}(s_i)$ cover $K$ and $\delta V(X_i)\le-c_i$ for $(V,a)\in B_{4r_i}(s_i)$. With cutoffs $\beta_i$ equal to one on $B_{2r_i}(s_i)$ and supported in $B_{3r_i}(s_i)$, put
\[
\alpha_i=\frac{\beta_i}{\max\{1,\sum_j\beta_j\}},\qquad w=\sum_i\alpha_i,\qquad X_s=\sum_i\alpha_i(s)X_i .
\]
Then $\delta V(X_s)\le-cw(s)$ with $c=\min_ic_i$, $w=1$ on $N_{4r}(K)$ for $r=\frac14\min_ir_i$, and $X_s=0$ when $E(s)\le b$, since $L-b=\Delta/2$. The energy $A_s(t)=E(\varphi^{X_s}_t\cdot s)$ satisfies $|A_s''|\le B_0w(s)^2$ for a constant $B_0$, because the fields range in a compact family. Choose $\tau\le\min\{1,c/(2B_0+2)\}$ so small that the flows up to time $\tau$ move every state by less than $\min\{r,d_*\}$. Then $A_s'\le-cw/2$ on $[0,\tau]$ and $A_s(\tau)\le E(s)-\gamma w(s)$ with $\gamma=c\tau/2$.

Apply $t\mapsto\varphi^{X_{s(t)}}_{u\tau}(E_t)$, $u\in[0,1]$, to a good path of height at most $L+\epsilon$ with $\epsilon<\gamma/2$. This is an admissible homotopy of good paths with fixed endpoints, and no perimeter increases. Slices within distance $2r$ of $K$ end with energy below $L-\gamma/2$, and the other slices move by less than $r$; since $d\ge|a-c|$, the output stays at distance at least $\rho=\min\{r,\gamma/2\}$ from $K$.

Exhaust $\{a=L\}\setminus\statL$ by the compact sets $K_k=\{E(s)=L,\ d(s,\statL)\ge1/k\}$, and fix the data of the $k$-th stage with displacement bound $d_k=2^{-k-4}\min\{1,\rho_1,\dots,\rho_{k-1}\}$. Choose $\epsilon_j\downarrow0$ with $\epsilon_j<\min_{k\le j}\gamma_k/4$, pass to a subsequence with $\mathcal H(E^j)\le L+\epsilon_j$, and apply the first $j$ stages to $E^j$. Later stages move states by less than $\sum_{k>m}d_k<\rho_m/8$, so the $j$-th output avoids $K_m$ for $j\ge m$, and every critical state of $S'$ is stationary. If output states at parameters $t_j$ have energies tending to $L$, the input states at $t_j$ have energies tending to $L$ as well, since no stage increases perimeter, and for each fixed $m$ the first $m$ stages move them by amounts tending to zero, because $w\to0$ when the energy drop tends to zero. With the summable tail this shows $\crit(S')\subset\crit(S)$. The outputs are good paths, so their heights are at least $L$ by Corollary~\ref{cor:good-width}, and they tend to $L$.
\end{proof}

\subsection{Almost minimizing slices}

\begin{definition}\label{def:am}
Let $B\subset M$ be open and $\epsilon>0$. A Caccioppoli set $E$ is \emph{$\epsilon$-almost minimizing in $B$} if there is no mass-continuous admissible path $\{F_s\}_{s\in[0,1]}$ with $F_0=E$, with all $F_s\triangle E$ contained in one compact subset of $B$, and with
\[
\Per(F_s)\le\Per(E)+\epsilon/8\quad(s\in[0,1]),\qquad \Per(F_1)\le\Per(E)-\epsilon .
\]
For $r>0$ let $\pairs$ be the set of precompact open sets $B$ with $B\cap\overline C=\varnothing$ or $B\subset N_r(C)$. A pair $(B_1,B_2)\in\pairs\times\pairs$ is \emph{admissible} if $d(B_1,B_2)\ge4\min\{\diam B_1,\diam B_2\}$, and $E$ is $\epsilon$-almost minimizing in the pair if it is so in $B_1$ or in $B_2$.
\end{definition}

The paths in Definition~\ref{def:am} may change the topology of $E$; this is more information than almost minimality with respect to isotopies.

\begin{lemma}\label{lem:extension}
Let $\{E_t\}$ be mass-continuous, and let $\{F_s\}$ violate Definition~\ref{def:am} for $E_{t_0}$ in $B$. Put $D_s=E_{t_0}\triangle F_s$ and $E_{t,s}=E_t\triangle D_s$. If $\dmass(E_t,E_{t_0})<\epsilon/32$, then $E_{t,s}\triangle E_t=D_s$ lies in a fixed compact subset of $B$,
\[
\Per(E_{t,s})\le\Per(E_t)+\frac{3\epsilon}{16},\qquad \Per(E_{t,1})\le\Per(E_t)-\frac{15\epsilon}{16},
\]
and $(t,s)\mapsto E_{t,s}$ is continuous for $\dmass$.
\end{lemma}

\begin{proof}
By~\eqref{eq:relative-boundary}, $T_{E_{t,s}}-T_{F_s}=T_{E_t}-T_{E_{t_0}}$, so $|\Per(E_{t,s})-\Per(F_s)|<\epsilon/32$ and $|\Per(E_t)-\Per(E_{t_0})|<\epsilon/32$. Combine with the bounds on $\Per(F_s)$ and $\Per(F_1)$.
\end{proof}

\begin{proposition}[Localized almost-minimizing selection]\label{prop:selection}
Let $r>0$ and $0<\epsilon<\min\{\eta,\Delta/4\}$. Let $\{E_t\}\in\good$ be mass-continuous with $\mathcal H(E)\le L+\epsilon/8$. Then some $t$ satisfies
\begin{equation}\label{eq:selected-slice}
\Per(E_t)\ge L-\epsilon,\qquad \mu_{E_t}\bigl(\overline{N_r(C)}\bigr)\ge\eta/2,
\end{equation}
and $E_t$ is $\epsilon$-almost minimizing in every admissible pair.
\end{proposition}

\begin{proof}
The set $K$ of parameters satisfying~\eqref{eq:selected-slice} is compact, by continuity of the perimeter and upper semicontinuity of mass on the compact set $\overline{N_r(C)}$. It is nonempty by Corollary~\ref{cor:closed-non-escape}, and it misses $0$ and $1$ because the endpoint perimeters are at most $b<L-\epsilon$. Suppose that every $E_t$, $t\in K$, fails to be $\epsilon$-almost minimizing in some admissible pair $(B^t_1,B^t_2)$, with lowering paths in both members.

\emph{Disjoint choices.} For two pairs satisfying the separation condition with constant $2$, some member of the first pair has positive distance from some member of the second. Indeed, let $B$ have the smallest diameter among all four sets. If its distance from both members of the other pair were zero, the distance between those members would be at most $\diam B$, contradicting their separation. By Lemma~\ref{lem:extension}, the two lowering paths at $t$ extend to a common open interval around $t$. We can shrink each spatial region around the compact change set of its lowering path while retaining membership in $\pairs$ and separation.

Choose a minimal finite subcover $I_1,\dots,I_m$ of $K$, ordered by left endpoints. Minimality excludes containment and therefore puts the right endpoints in the same order. If $I_i$ met $I_{i+2}$, their union would contain $I_{i+1}$, again contradicting minimality. Shrink the intervals slightly, preserving the cover of $K$, so that even the closures of non-adjacent intervals are disjoint. For each overlapping pair of adjacent intervals, choose two spatial regions at positive distance. If $I_i$ receives different choices from its two neighbors, split it into two overlapping intervals, placing their overlap between the two neighboring overlaps. The two regions on this new overlap belong to the same admissible pair and are separated. This gives a cover of $K$ in which at most two intervals meet at any parameter, and their assigned regions have positive distance. The construction is the one-parameter combinatorial argument of De~Lellis--Tasnady~\cite[Lemma~3.3 and Proposition~3.4]{DLT13}.

\emph{The competitor.} Activate each lowering path on its interval by a continuous cutoff equal to one on a slightly smaller interval, the smaller intervals still covering $K$. At each parameter at most two modifications act, with change sets at positive distance, so their effects on the perimeter add. Each adds less than $\epsilon/4$, and at each $t\in K$ one of them is fully active and lowers the perimeter by more than $\epsilon/2$. The new path $\{E'_t\}$ is mass-continuous and good, with the same endpoints, and:
\begin{itemize}
\item if $t\in K$, then $\Per(E'_t)\le\Per(E_t)-\epsilon/4\le L-\epsilon/8$;
\item if $\Per(E_t)<L-\epsilon$, then $\Per(E'_t)<L-\epsilon/2$;
\item otherwise $\mu_{E_t}(\overline{N_r(C)})<\eta/2$. Only modifications in regions of the second type, $O\subset N_r(C)$, can change the perimeter measure on $\overline C$. Each such modification increases the mass in $O$ by less than $\epsilon/4$, since its changes have compact support in $O$ and the perimeter outside $O$ is unchanged. Bound all of the new mass in these regions by their original mass plus the excess, and count the remaining mass on $\overline C$ unchanged. The regions are disjoint and there are at most two, so
\[
\mu_{E'_t}(\overline C)
\le\mu_{E_t}(\overline{N_r(C)})+\epsilon/2<\eta.
\]
\end{itemize}
Hence no slice of $\{E'_t\}$ satisfies the conclusion of Corollary~\ref{cor:closed-non-escape}, a contradiction.
\end{proof}

At a point $p\in\intM$ we use metric annuli $A(p;s,t)=B_t(p)\setminus\overline{B_s(p)}$ with $t<d(p,\partial M)$, and at $p\in\partial M$ the relative annuli of Fermi coordinates~\cite[\S2]{LZ17}.

\begin{corollary}\label{cor:am-annuli}
Let $r>0$, and let $\{E^j_t\}\subset\good$ be mass-continuous paths with $\mathcal H(E^j)\le L+\epsilon_j/8$ and $\epsilon_j\to0$. There are slices $E_j=E^j_{t_j}$ with $\Per(E_j)\to L$ and a subsequence such that $|\partial_IE_j|\to V$ locally, $(V,L)\in\crit(\{E^j\})$, $|V|(\overline{N_r(C)})\ge\eta/2$, and the following holds. Every $p\in M$ has $r_{\mathrm{am}}(p)>0$ such that for every annulus $A$ centered at $p$ with outer radius less than $r_{\mathrm{am}}(p)$ there is $J(A)$ with $E_j$ $\epsilon_j$-almost minimizing in $A$ for $j\ge J(A)$.
\end{corollary}

\begin{proof}
Proposition~\ref{prop:selection} gives the slices; the mass bound passes to the limit by upper semicontinuity on the compact set $\overline{N_r(C)}$. Choose a countable basis of precompact relative balls belonging to $\pairs$: near $\overline C$ balls in $N_r(C)$, away from $\overline C$ balls whose closures miss $\overline C$. By a diagonal argument, for each basis ball the slices are eventually almost minimizing in it or eventually not. Call $p$ bad if no basis ball around $p$ is eventually almost minimizing. Two bad points would have small separated basis neighbourhoods forming an admissible pair, contradicting Proposition~\ref{prop:selection}; so there is at most one bad point. At a good point every small annulus lies in an eventually almost minimizing ball. At the bad point $p$, fix a small annulus $A(p;s,t)$ inside an allowed ball, and a basis ball containing $p$ of diameter less than $s/10$ inside $B_{s/10}(p)$; the two form an admissible pair, and the ball is eventually not almost minimizing, so the annulus eventually is.
\end{proof}
\section{The index bound}\label{ch:index}

We deform a minimizing sequence so that its critical set contains no stationary state of index at least two. The argument is the one-parameter case of the deformation of Marques--Neves~\cite{MN16}, carried out in the space of augmented states. One point requires care on a noncompact manifold. The set of stationary states of index at least two need not be closed: stationary boundaries of slabs translated to infinity in a warped product can have two negative directions and still converge locally to zero. It is, however, relatively open in $\statL$, and we exhaust it by compact sets at positive distance from its complement.

For a state $s$ and $X_1,X_2\in\Xtan$ write $A_s(v)=E(F_v\cdot s)$, where $F_v$ is the time-one flow of $v_1X_1+v_2X_2$.

\begin{lemma}\label{lem:negative-disk}
Suppose that on an open set $\mathcal O$ of states $D^2_vA_s(v)\le-\kappa\,\mathrm{Id}$ for $|v|\le\tau$, with $\kappa,\tau>0$. For every continuous path $s:[0,1]\to\mathcal O$ and every $e>0$ there is a continuous $w:[0,1]\to S^1$ with
\[
E\bigl(F_{u\tau w(t)}\cdot s(t)\bigr)\le E(s(t))+e\quad(u\in[0,1]),\qquad
E\bigl(F_{\tau w(t)}\cdot s(t)\bigr)\le E(s(t))-\kappa\tau^2/4 .
\]
Every stationary state of index at least two has a neighbourhood $\mathcal O$ and fields $X_1,X_2$ with this property.
\end{lemma}

\begin{proof}
Let $\beta(t)=D_vA_{s(t)}(0)\in\R^2$ and $0<\eta_0\le\min\{\kappa\tau/4,\sqrt{2\kappa e}\}$. A polygonal map uniformly $\eta_0$-close to $\beta$, with vertices perturbed so that no segment passes through the origin, gives a nowhere vanishing $\widetilde\beta$; put $w=-\widetilde\beta/|\widetilde\beta|$. Then $\beta\cdot w\le\eta_0$, and Taylor's formula gives, for $0\le q\le\tau$,
\[
A_{s(t)}(qw)-A_{s(t)}(0)\le\eta_0q-\kappa q^2/2\le\eta_0^2/(2\kappa)\le e,
\]
with the value at most $-\kappa\tau^2/4$ at $q=\tau$. At a stationary state of index at least two, choose $X_1,X_2$ spanning a negative space. By Lemma~\ref{lem:augmented} the Hessian $D^2_vA_s(0)$ is the negative definite matrix of $Q_V$ on this space, and continuity of $D^2_vA_s(v)$ in $(s,v)$ gives $\mathcal O$, $\kappa$ and $\tau$. The defect $a-|V|(M)$ is constant along the action and does not enter.
\end{proof}

\begin{lemma}\label{lem:avoidance}
Let $K\subset\aug$ be a compact set of stationary states of energy $L$ and index at least two, and let $d_*>0$. There are $c,\rho>0$ such that, with $\theta=\min\{c/16,\Delta/32,1/16\}$, the following holds whenever $x\ge0$, $e>0$ and $x+2e<\theta$. Every good path of height at most $L+x$ is homotopic, through good paths with the same endpoints and of height at most $L+x+2e$, to a good path $s'$ with $d(s'([0,1]),K)\ge\rho$. Each state $s'(t)$ lies within $d_*$ of a state $s(\sigma)$ of the original path with $E(s(\sigma))\ge E(s'(t))-2e$. If $x_j,e_j\to0$ and $E(s'_j(t_j))\to L$, the corresponding $\sigma_j$ satisfy $E(s_j(\sigma_j))\to L$ and $d(s'_j(t_j),s_j(\sigma_j))\to0$.
\end{lemma}

\begin{proof}
Cover $K$ by finitely many balls $B_{r_i}(s_i)$, $s_i\in K$, $r_i<\Delta/32$, such that Lemma~\ref{lem:negative-disk} applies on $B_{8r_i}(s_i)$ with constants $\kappa_i,\tau_i$. Put $r=\min_ir_i/20$, shrink the $\tau_i$ so that every disk moves every state of $\aug$ by less than $d_0=\min\{r/4,d_*/100\}$, and set $c=\min_i\kappa_i\tau_i^2/4$, $\rho=\min\{3r/4,c/2\}$. These constants are fixed before the path is chosen.

Subdivide the parameter interval so that every edge has image of diameter less than $\min\{r,d_*/100\}$, and call an edge dangerous if its image meets $N_r(K)$; it then lies in one ball $B_{2r_i}(s_i)$. The endpoints of a good path have energy at most $b=L-\Delta/2$, so they lie on no dangerous edge. First move each vertex of a dangerous edge along the disk of Lemma~\ref{lem:negative-disk} assigned to one of its dangerous edges, with overshoot $e$; the vertex ends with energy at most $L+x-c$. Using reparametrizations that pause at the ends of each edge, insert the vertex tracks at the ends of the edges; this is a homotopy of height at most $L+x+e$ with fixed global endpoints. Each new dangerous edge, including its two vertex tracks, lies in the ball of its disk; push it along that disk by Lemma~\ref{lem:negative-disk} with overshoot $e$, keeping its ends fixed by the same pausing device. The homotopy has height at most $L+x+2e$. At the end every dangerous edge has energy at most $L+x+e-c<L-15c/16$, hence distance at least $c/2$ from $K$, and every safe edge, originally at distance at least $r$, has moved by less than $r/4$. Every point has moved by at most $2d_0+\min\{r,d_*/100\}<d_*$ from an original point of its edge, and used at most two overshoots. If the final energies tend to $L$, the points lie on safe edges and the disk parameters along vertex tracks tend to zero by the Taylor estimate, which gives the last assertion. The disks are compactly supported diffeomorphisms, so all paths remain good and admissible.
\end{proof}

\begin{proposition}\label{prop:index}
Let $S\subset\good$ satisfy $\mathcal H\to L$ and $\crit(S)\subset\statL$. There is $\widehat S\subset\good$ with $\mathcal H\to L$, with the endpoints of the paths retained, such that $\crit(\widehat S)\subset\crit(S)$ and $\inda(V)\le1$ for every $(V,L)\in\crit(\widehat S)$.
\end{proposition}

\begin{proof}
Let $\mathcal B$ be the set of states in $\statL$ of index at least two. By Lemma~\ref{lem:augmented}, a negative definite matrix of $Q_V$ on a fixed pair of fields stays negative definite nearby, so $\mathcal B$ is relatively open in $\statL$. Its complement contains $(0,L)$. The sets
\[
K_k=\{s\in\statL:\ d(s,\statL\setminus\mathcal B)\ge1/k\}
\]
are compact and exhaust $\mathcal B$. Apply Lemma~\ref{lem:avoidance} to $K_k$ with displacement $d_k=2^{-k-4}\min\{1,\rho_1,\dots,\rho_{k-1}\}$ and record $c_k,\rho_k,\theta_k$. Choose $\epsilon_j\downarrow0$ with $(2j+1)\epsilon_j<\min\{1/j,\theta_1,\dots,\theta_j\}$, pass to a subsequence with heights at most $L+\epsilon_j$, and apply stages $1,\dots,j$ to the $j$-th path with $x=(2k-1)\epsilon_j$ and $e=\epsilon_j$ at stage $k$. Then the height after stage $k$ is at most $L+(2k+1)\epsilon_j$, and since $\sum_{k>m}d_k<\rho_m/16$ the final path stays at distance at least $15\rho_m/16$ from $K_m$ for $j\ge m$. Hence no critical state lies in $\mathcal B$. To see $\crit(\widehat S)\subset\crit(S)$, trace a near-critical final state back through the stages $j,\dots,m+1$: the energy drops by at most $2(j-m)\epsilon_j\to0$ and the distance by at most $\sum_{k>m}d_k$. The last assertion of Lemma~\ref{lem:avoidance} handles the first $m$ stages. Letting $m\to\infty$ and using that $\crit(S)$ is closed gives the claim.
\end{proof}

\begin{lemma}\label{lem:index-lsc}
If stationary varifolds $V_j$ converge locally to $V$, then $V$ is stationary and $\inda(V)\le\liminf_j\inda(V_j)$.
\end{lemma}

\begin{proof}
First variations and the entries of second variation matrices are integrals of continuous compactly supported functions on $G_n(M)$, so they converge. A negative definite limiting matrix is negative definite for all large $j$.
\end{proof}

\begin{lemma}\label{lem:multiplicity}
Let $V=\sum_\alpha m_\alpha|\Sigma_\alpha|$ be a stationary varifold, where $\Sigma=\bigcup_\alpha\Sigma_\alpha$ is a free boundary minimal hypersurface with connected components $\Sigma_\alpha$, possibly one-sided, and $m_\alpha\in\N$. Then $|\Sigma|$ is stationary and $\inda(|\Sigma|)=\inda(V)$.
\end{lemma}

\begin{proof}
Only finitely many components meet the support of finitely many fields in $\Xtan$, and their compact parts meeting that support are pairwise at positive distance. Let $f$ be a positive smooth function equal to the constant $m_\alpha^{-1/2}$ near the relevant compact part of $\Sigma_\alpha$ and to one far away. For $X$ in a finite-dimensional space of fields, $fX\in\Xtan$, and $f$ is constant wherever $X$ meets $\Sigma$, so
\[
Q_V(fX)=\sum_\alpha m_\alpha m_\alpha^{-1}Q_{|\Sigma_\alpha|}(X)=Q_{|\Sigma|}(X).
\]
Multiplication by $f$ is injective, so negative spaces of $|\Sigma|$ give negative spaces of $V$ of the same dimension; using $m_\alpha^{1/2}$ instead gives the converse. Using $m_\alpha^{-1}$ and first variations gives stationarity of $|\Sigma|$. No global normal is used.
\end{proof}
\section{Regularity}\label{ch:regularity}

The mod $2$ free boundary regularity theorem of Guang--Li--Wang--Zhou~\cite[Theorem~4.6]{GLWZ20} is stated on a compact ambient manifold. We use its replacement argument in local charts, following Li--Zhou~\cite{LZ17}. The point to check is that local varifold convergence suffices for the replacements, even when the masses of the approximating cycles need not converge to the total mass of their limit.

For an open set $B$, a relative cycle $\tau\in\fcy_n(M,\partial M;\Z_2)$ is \emph{$(\epsilon,\delta)$-almost minimizing in $B$ with respect to the flat norm} if there is no finite sequence $\tau=\tau_0,\tau_1,\dots,\tau_m$ with all $\tau_i-\tau$ supported in a compact subset of $B$,
\[
\mathcal F(\tau_i-\tau_{i-1})\le\delta,\qquad \mathbf M(\tau_i)\le\mathbf M(\tau)+\delta,\qquad \mathbf M(\tau_m)<\mathbf M(\tau)-\epsilon ,
\]
where $\mathcal F$ is the relative flat norm~\cite[\S4]{LZ17}\cite[\S4]{GLWZ20}. We write $\tau\in\mathscr A_n(B;\epsilon,\delta;\mathcal F)$. The notion of Definition~\ref{def:am} implies this one on slightly smaller annuli (Proposition~\ref{prop:norm-bridge}).

\begin{proposition}[Local regularity in the free boundary setting]\label{prop:regularity}
Let $E_j$ be Caccioppoli sets with $\Per(E_j)\le\Lambda$ and $\epsilon_j\to0$, such that $|\partial_IE_j|$ converges locally to a stationary varifold $V$. Assume that every $p\in M$ has $r_{\mathrm{am}}(p)>0$ such that for every annulus $A$ centered at $p$ with outer radius less than $r_{\mathrm{am}}(p)$, $E_j$ is $\epsilon_j$-almost minimizing in $A$ for $j\ge J(A)$. Then
\[
V=\sum_\alpha m_\alpha|\Sigma_\alpha|,\qquad m_\alpha\in\N ,
\]
where the support $\Sigma=\bigcup_\alpha\Sigma_\alpha$ is empty or a free boundary minimal hypersurface in the sense of Definition~\ref{def:fbmh} with connected components $\Sigma_\alpha$. The decomposition is locally finite.
\end{proposition}

\begin{proof}
\emph{Step 1: the input of the regularity theory.} Fix $p$ and annuli $A_0\Subset A$ centered at $p$ with outer radius less than $r_{\mathrm{am}}(p)$. By Proposition~\ref{prop:norm-bridge} there are $\delta_j\to0$ such that $T_{E_j}\in\mathscr A_n(A_0;\epsilon_j,\delta_j;\mathcal F)$ for large $j$. The currents $T_{E_j}$ are the same for all annuli, have mass $\Per(E_j)\le\Lambda$, and their varifolds converge to $V$ on every compact subset of $M$. Thus, near every point, $V$ satisfies the hypotheses of~\cite[Theorem~4.6]{GLWZ20}: it is stationary with free boundary and $\Z_2$-almost minimizing in small annuli, with approximating cycles that converge only locally.

\emph{Step 2: localization of the proof.} The proof of~\cite[Theorem~4.6]{GLWZ20} follows~\cite[\S5]{LZ17}: replacements are constructed in compact annular regions~\cite[Proposition~5.3]{LZ17}, they are regular~\cite[Lemma~5.5]{LZ17}, density bounds and tangent cones are analysed~\cite[Lemmas~5.6, 5.8 and Proposition~5.10]{LZ17}, and successive replacements are glued and the center is removed~\cite[\S5.3]{LZ17}. The mod $2$ coefficients enter only through the regularity of locally mass minimizing currents, which~\cite[Theorem~4.6]{GLWZ20} supplies. All these arguments take place in a fixed small chart around $p$, with three exceptions, which we handle as follows.
\begin{enumerate}[label=(\alph*)]
\item \emph{Constrained minimization.} For fixed $j$, the replacement $\tau^*_j$ minimizes mass among the endpoints of $\delta_j$-fine chains starting at $T_{E_j}$, with ceiling $\mathbf M(T_{E_j})+\delta_j$ and changes in a fixed compact annular region $K$. All competitors differ from $T_{E_j}$ only in $K$. They are boundaries of Caccioppoli sets contained in the compact set $\overline{E_j}\cup K$ (Lemma~\ref{lem:filling}), so $BV$ compactness gives a minimizer for each $j$. No support bound uniform in $j$ is needed. The minimizer is locally mass minimizing in the interior of $K$ and is still $(\epsilon_j,\delta_j)$-almost minimizing, as in~\cite[Proposition~5.3]{LZ17}.
\item \emph{Mass identities.} The identity $|V^*|(M)=|V|(M)$ for the replacement $V^*$ in~\cite[Proposition~5.3]{LZ17} is replaced by a local one. Let $\psi\in C_c(M)$ be equal to one near $K$. Since $\tau^*_j$ and $T_{E_j}$ agree outside $K$, and $\mathbf M(T_{E_j})-\epsilon_j\le\mathbf M(\tau^*_j)\le\mathbf M(T_{E_j})$,
\[
\int\psi\,d\bigl(|\tau^*_j|-|T_{E_j}|\bigr)=\mathbf M(\tau^*_j)-\mathbf M(T_{E_j})\to0 .
\]
Hence $V^*=V$ outside $K$ and $|V^*|(B)=|V|(B)$ for every open $B$ containing a neighbourhood of $K$. This is the only form of the mass identity used in the subsequent analysis of tangent cones and gluing. Stationarity of $V^*$ across $\partial K$ follows from the almost minimality inherited by $\tau^*_j$.
\item \emph{Compactness of stable hypersurfaces.} The regularity and compactness of the replacements in the interior of $K$ use the stable compactness theorem~\cite[Theorem~2.13]{LZ17} on simply connected relative open sets, with curvature estimates for stable free boundary minimal hypersurfaces~\cite[Theorem~1.1]{GLZ20}. These are local estimates in a chart with bounded geometry; annular regions in dimension $n+1\ge3$ are simply connected, and Fermi half-annuli are contractible. Two-sidedness of the local minimizers comes from their set phases in the chart (Lemma~\ref{lem:filling}), so no orientation of $M$ is needed.
\end{enumerate}
With these modifications the proof of~\cite[Theorem~4.6]{GLWZ20} shows that every point of $M$ has a neighbourhood in which $\operatorname{spt}V$ is empty or a smooth almost properly embedded free boundary minimal hypersurface carrying $V$ with locally constant positive integer multiplicity. These local descriptions agree on overlaps, $\operatorname{spt}V$ is closed, and the monotonicity formula and local finiteness of $|V|$ show that only finitely many sheets meet each compact set.
\end{proof}

\begin{remark}
Since mass may escape to infinity, $|V|(M)$ may be strictly smaller than $\lim_j\Per(E_j)$. The proof above never identifies the two; it uses only the convergence of $|\partial_IE_j|$ on compact sets and the compactly supported identity in~(b).
\end{remark}
\section{Proof of the main theorem}\label{ch:proof}

We keep Notation~\ref{not:target}. First we produce, for each $r>0$, a free boundary minimal hypersurface meeting $\overline{N_r(C)}$; then we let $r\to0$.

\begin{proposition}[Localization at fixed radius]\label{prop:fixed-r}
For every $r>0$ there is a free boundary minimal hypersurface $\Sigma_r$ with
\[
\mathcal H^n(\Sigma_r)\le L,\qquad \inda(\Sigma_r)\le1,\qquad \Sigma_r\cap\overline{N_r(C)}\ne\varnothing .
\]
\end{proposition}

\begin{proof}
By Corollary~\ref{cor:good-width} there is a sequence $S\subset\good$ with $\mathcal H\to L$. By Proposition~\ref{prop:pull-tight} we may assume $\crit(S)\subset\statL$, and by Proposition~\ref{prop:index} that, in addition, every $(V,L)\in\crit(S)$ has $\inda(V)\le1$. Neither deformation is mass-continuous, so we now apply Proposition~\ref{prop:mass-preparation} to the $j$-th path with $\epsilon<1/j$ and $\xi=\xi_j$. The functions $f_i$ in the metric $d$ may be taken Lipschitz, and then $|\int f_i\,d(V-W)|$ is bounded by a constant depending on $f_i$ times the $\mathbf F$-distance of $V$ and $W$. Hence $\xi_j$ can be chosen so that the prepared slices satisfy $d(s(\widetilde E^j_t),s(E^j_t))<1/j$ for all $t$. The prepared paths are mass-continuous good paths with the same endpoints, their heights tend to $L$, and their critical set is contained in the previous one. Its states are stationary with index at most one.

Apply Corollary~\ref{cor:am-annuli} to the prepared sequence, with $\epsilon_j\to0$ satisfying $\mathcal H(\widetilde E^j)\le L+\epsilon_j/8$ and $\epsilon_j<\min\{\eta,\Delta/4\}$. It gives a critical state $(V,L)$, so $V$ is stationary with $\inda(V)\le1$ and $|V|(M)\le L$, together with $|V|(\overline{N_r(C)})\ge\eta/2$ and the almost minimizing property in small annuli. By Proposition~\ref{prop:regularity}, $V=\sum_\alpha m_\alpha|\Sigma_\alpha|$ with $\Sigma_r=\operatorname{spt}V$ nonempty, and $\Sigma_r$ meets $\overline{N_r(C)}$. Lemma~\ref{lem:multiplicity} gives $\inda(\Sigma_r)=\inda(V)\le1$, and $\mathcal H^n(\Sigma_r)\le|V|(M)\le L$.
\end{proof}

\begin{lemma}\label{lem:lower-density}
For every compact $K\subset M$ there are $c_K,r_K>0$ such that every free boundary minimal hypersurface $\Gamma$ satisfies
\[
\mathcal H^n(\Gamma\cap B_\rho(x))\ge c_K\rho^n\qquad(x\in\Gamma\cap K,\ 0<\rho<r_K).
\]
\end{lemma}

\begin{proof}
At centers on $\partial M$ this is the boundary monotonicity formula~\cite[Theorem~2.3]{LZ17}, since the density of $|\Gamma|$ at such a point is at least $\omega_n/2$. At interior centers far from $\partial M$ compared with $\rho$, use the interior monotonicity formula. If $x$ has distance $h$ to $\partial M$ with $h$ small compared with $\rho$, interior monotonicity gives area at least $c\,h^n$ in a ball of radius $h/2$ around $x$. This ball lies in the boundary-centered ball of radius $2h$ around a nearest point $q\in\partial M$, and boundary monotonicity centered at $q$, which does not require $q\in\Gamma$, propagates the ratio to radius comparable to $\rho$. The constants are uniform on a fixed chart cover of a neighbourhood of $K$.
\end{proof}

\begin{proposition}[Local compactness with an index bound]\label{prop:index-compactness}
Let $\Sigma_j$ be free boundary minimal hypersurfaces with $\mathcal H^n(\Sigma_j)\le L$ and $\inda(\Sigma_j)\le1$. After passing to a subsequence, $|\Sigma_j|$ converges locally to $V=\sum_\alpha m_\alpha|\Sigma_\alpha|$, $m_\alpha\in\N$, whose support is empty or a free boundary minimal hypersurface, with $|V|(M)\le L$ and $\inda(\operatorname{spt}V)\le1$.
\end{proposition}

\begin{proof}
Let $v$ be a compactly supported normal section of $\Sigma_j$ whose support avoids the touching set $\operatorname{int}\Sigma_j\cap\partial M$. At a true boundary point the unit normal of $\Sigma_j$ is tangent to $\partial M$ by orthogonality, so in Fermi coordinates $v$ extends, constantly in the normal direction, to a field $X\in\Xtan$ with $X^\perp=v$ on $\Sigma_j$; away from $\partial M$ use a tubular neighbourhood. For a free boundary minimal hypersurface the second variation along $X$ is the Jacobi form of $X^\perp$~\cite[\S2.1]{GWZ21}, and fields with disjoint supports are $Q$-orthogonal. Hence, for any two disjoint open sets, $\Sigma_j$ is stable for such sections in at least one of them. A diagonal argument over a countable basis gives a subsequence and a set $Y$ of at most one point such that every point of $M\setminus Y$ has a neighbourhood in which the $\Sigma_j$ are eventually stable for sections avoiding the touching set.

On such neighbourhoods the curvature estimate~\cite[Theorem~1.4]{GWZ21} and graphical compactness give smooth local convergence with finite multiplicity to a smooth almost properly embedded free boundary minimal hypersurface; at $Y$, the analysis of~\cite[\S4]{GWZ21}, which relies on the removable singularity theorems~\cite[Theorems~27 and~28]{ACS18}, shows that the limit extends smoothly. This is the argument of~\cite[Theorem~1.1]{GWZ21}; all its estimates are local, in charts around the point under consideration, so it applies on the noncompact $M$ on every compact set, and a diagonal sequence over an exhaustion gives the local limit $V$. The mass bound follows from lower semicontinuity on compact sets. By Lemma~\ref{lem:index-lsc}, $\inda(V)\le1$, and Lemma~\ref{lem:multiplicity} gives $\inda(\operatorname{spt}V)\le1$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
By Remark~\ref{rmk:cracks} we may assume that $U$ is a smooth domain. Proposition~\ref{prop:target} gives a connected component $C$ of $U$ with $L=\Word(C)\le W(U)$. For $j\in\N$ let $\Sigma_j$ be given by Proposition~\ref{prop:fixed-r} with $r=1/j$, and choose $p_j\in\Sigma_j\cap\overline{N_{1/j}(C)}$. These points lie in the compact set $\overline{N_1(C)}$, so after passing to a subsequence $p_j\to p\in\overline C$, and by Proposition~\ref{prop:index-compactness} $|\Sigma_j|\to V$ locally.

Let $\rho>0$ be small. For large $j$, $B_{\rho/2}(p_j)\subset\overline B_\rho(p)$, and Lemma~\ref{lem:lower-density} with $K=\overline{N_1(C)}$ and upper semicontinuity of weak convergence on the compact set $\overline B_\rho(p)$ give
\[
|V|\bigl(\overline B_\rho(p)\bigr)\ge\limsup_j\mathcal H^n\bigl(\Sigma_j\cap\overline B_\rho(p)\bigr)\ge c_K(\rho/2)^n>0 .
\]
Hence $p\in\operatorname{spt}V$, so $\Sigma=\operatorname{spt}V$ is a free boundary minimal hypersurface with
\[
\mathcal H^n(\Sigma)\le|V|(M)\le L\le W(U),\qquad \inda(\Sigma)\le1,\qquad p\in\Sigma\cap\overline C\subset\Sigma\cap\overline U .
\]
The connected component of $\Sigma$ through $p$ is complete, and by the remark after Definition~\ref{def:fbmh} it satisfies the area and index bounds of Theorem~\ref{thm:main}.
\end{proof}

\appendix
\section{Mass-continuous paths}\label{app:mass}

In this appendix we prove Proposition~\ref{prop:mass-preparation}. Throughout, $K\subset M$ is compact and $\dmass(E,F)=\Per(E\triangle F)$.

\begin{lemma}\label{lem:anchored}
There is $a_K<\infty$ such that $\Vol(D)\le a_K\Per(D)$ for every Caccioppoli set $D\subset K$. The Caccioppoli sets contained in $K$ form a complete metric space for $\dmass$.
\end{lemma}

\begin{proof}
Since $M$ is connected and noncompact, there are finitely many coordinate cubes or half-cubes $Q_0,\dots,Q_m$, with $\overline{Q_0}\cap K=\varnothing$, covering $K$ and connected through overlaps of positive volume. On each cube the Poincaré inequality $\int_{Q_i}|u-u_i|\le c_i|Du|(Q_i\cap\intM)$ holds for $u\in BV$, where $u_i$ is the mean value; no trace on $\partial M$ enters because the cubes are coordinate boxes. For $u=\chi_D$ we have $u_0=0$, and comparing mean values along a spanning tree of the overlap graph bounds every $u_i$, and then $\Vol(D)$, by a multiple of $\Per(D)$. If $\{E_j\}$ is $\dmass$-Cauchy, it is $L^1$-Cauchy by the first part, its limit $E$ has finite perimeter by lower semicontinuity, and lower semicontinuity applied to $E_j\triangle E_k$ gives $\dmass(E_j,E)\le\liminf_k\dmass(E_j,E_k)$.
\end{proof}

Testing the trace of $\chi_D$ on $\partial M$ with a compactly supported extension $Z$ of the outward normal of $\partial M$ near $K$ gives
\begin{equation}\label{eq:full-perimeter}
\int_{\partial M}\operatorname{tr}\chi_D\le\|\operatorname{div}Z\|_\infty\Vol(D)+\Per(D)\le z_K\Per(D)\qquad(D\subset K),
\end{equation}
so the perimeter of the extension of $D$ by zero across $\partial M$ is bounded by a multiple of $\Per(D)$.

\begin{lemma}\label{lem:fine-chains}
There is $C_K<\infty$ with the following property. If $E\triangle F\subset K$ and $\delta=\Per(E\triangle F)$, then for every $\epsilon>0$ there is a chain $E=H_0,H_1,\dots,H_N=F$ with
\[
\dmass(H_i,H_{i-1})<\epsilon,\qquad \dmass(H_i,E)\le C_K\delta ,
\]
such that every $H_i$ lies between $E\cap F$ and $E\cup F$, and the chain is monotone if $E\subset F$ or $F\subset E$.
\end{lemma}

\begin{proof}
First let $A\subset\R^{d}$, $d=n+1$, have finite perimeter and compact support. For a coordinate $x_i$, the function $s\mapsto\mathcal H^{d-1}(A\cap\{x_i=s\})$ is a nonnegative compactly supported $BV$ function with total variation at most $\Per(A)$, so it is at most $\Per(A)/2$ almost everywhere. Take a fine grid of cubes, translated so that the faces are generic, and order the cubes lexicographically. The new boundary of $A\cap R$, for an initial segment $R$, lies in at most $2d-1$ hyperplanes, so $\Per(A\cap R)\le(d+1)\Per(A)$. Consecutive prefixes differ by $A\cap Q$ for one cube $Q$ of side $h$, with $\Per(A\cap Q)\le|D\chi_A|(Q)+2dh^{d-1}$, which tends to zero uniformly as $h\to0$ because $|D\chi_A|$ has no atoms.

Now let $D=E\triangle F$. Cut $D$ along generic faces of a fixed finite system of boxes covering $K$ into pieces $D_\alpha$ lying in single charts. By coarea the new faces have area at most a constant times $\Vol(D)$, so by Lemma~\ref{lem:anchored} and~\eqref{eq:full-perimeter} the Euclidean perimeters of the chart images of the $D_\alpha$ sum to at most a constant times $\Per(D)$. Apply the construction above to the pieces one after another, and transfer it back. This gives an increasing chain $\varnothing=Q_0\subset\dots\subset Q_N=D$ with small steps and $\Per(Q_i)\le C_K\Per(D)$. Put $H_i=E\triangle Q_i$; symmetric difference with $E$ is an isometry for $\dmass$.
\end{proof}

\begin{proposition}\label{prop:mass-path}
Under the hypotheses of Lemma~\ref{lem:fine-chains} there is a $\dmass$-continuous path $\{H_s\}$ from $E$ to $F$ with the same inclusions and monotonicity, changing only in $E\triangle F$, with
\[
\dmass(H_s,E)\le(C_K+1)\delta,\qquad \Per(H_s)\le\Per(E)+(C_K+1)\delta .
\]
\end{proposition}

\begin{proof}
Let $r=1/(4C_K+4)$ and $\epsilon_k=\delta r^k$. Start with a chain from Lemma~\ref{lem:fine-chains} of fineness $\epsilon_1$, with vertices placed at increasing parameters. At stage $k+1$ refine every edge by Lemma~\ref{lem:fine-chains} with fineness $\epsilon_{k+1}$, keeping the old vertices. The left-endpoint step maps $h_k$ satisfy $\sup_s\dmass(h_{k+1}(s),h_k(s))\le C_K\epsilon_k$, which is summable with sum less than $\delta/4$. By Lemma~\ref{lem:anchored} they converge uniformly to a map $H$. Two parameters closer than the mesh of the $k$-th partition have values within $\epsilon_k+2\sum_{l\ge k}C_K\epsilon_l$, so $H$ is $\dmass$-continuous. Inclusions and monotonicity pass to the limit, and the perimeter bound follows from~\eqref{eq:mass-controls-F}.
\end{proof}

By~\eqref{eq:mass-controls-F} and Lemma~\ref{lem:anchored}, a $\dmass$-continuous path in $K$ is admissible.

\begin{lemma}\label{lem:strict-bv}
Let $\{E_t\}$ be an admissible path in $K$. For every $\xi>0$ there is $\delta>0$ such that if $H\subset K$, $|s-t|<\delta$, $\Vol(H\triangle E_s)<\delta$ and $\Per(H)\le\max\{\Per(E_s),\Per(E_t)\}+\delta$, then $\mathbf F_K(|\partial_IH|,|\partial_IE_s|)<\xi$ and $|\Per(H)-\Per(E_s)|<\xi$.
\end{lemma}

\begin{proof}
Otherwise there are violating $H_k$, $s_k,t_k\to s_*$ and $\delta_k\to0$. Then $H_k\to E:=E_{s_*}$ in $L^1$, and continuity of $\Per(E_t)$ with lower semicontinuity gives $\Per(H_k)\to\Per(E)$. A subsequential varifold limit $V$ satisfies $|V|\ge\mu_E$ on $\intM$ and has the same total mass, so $|V|=\mu_E$. Lift the boundary measures to their unit normals and pass to a limit $\lambda$. Its base measure is $\mu_E$, and distributional convergence of the indicators shows that the conditional measure $\lambda_x$ has barycenter $\nu_E(x)$ for $\mu_E$-a.e.\ $x$. A probability measure on the unit sphere with barycenter a unit vector is the Dirac mass at that vector, so $V=|\partial_IE|$, a contradiction.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:mass-preparation}]
Let $D_K=C_K+1$ and let $\delta_*$ be given by Lemma~\ref{lem:strict-bv} for the error $\xi/8$. Choose
\[
0<\nu<\min\Bigl\{\frac{\epsilon}{2(1+3D_K)},\ \frac{\delta_*}4,\ \frac{\xi}{48D_K},\ \frac{\xi}{48(1+a_K)D_K}\Bigr\}.
\]
By Lemma~\ref{lem:nonconcentration} choose the boxes of Lemma~\ref{lem:cell-interpolation} so that every slice has perimeter at most $\nu$ in every box, and let $B$ be their face constant. Sample the path so finely that consecutive samples $E_s,E_t$ differ in volume by less than $\min\{\delta_*/4,\xi/8,\nu/(2B+2)\}$, that $|s-t|<\delta_*$, and that the oscillation of the path on each sample interval is less than $\xi/8$ in volume, perimeter and $\mathbf F_K$. Between $E_s$ and $E_t$ take only the completed-cell vertices $F_k$ of the construction in Lemma~\ref{lem:cell-interpolation}, ordered as there. They lie between $E_s\cap E_t$ and $E_s\cup E_t$, and
\[
\Per(F_k)\le H+\nu,\qquad \dmass(F_k,F_{k+1})<3\nu .
\]
Join consecutive vertices by Proposition~\ref{prop:mass-path}. Along these bridges the height is at most $H+(1+3D_K)\nu<H+\epsilon$, the $\dmass$-distance to the nearest vertex is at most $3D_K\nu$, and the volume distance is at most $3a_KD_K\nu$. Lemma~\ref{lem:strict-bv} applies to the vertices, and~\eqref{eq:mass-controls-F} transfers its conclusion to the bridges. Together with the oscillation bound this gives the estimate of Proposition~\ref{prop:mass-preparation}. The endpoints and the compact set $K$ are unchanged.
\end{proof}
\section{From almost minimizing sets to almost minimizing cycles}\label{app:norm-bridge}

Definition~\ref{def:am} uses mass-continuous paths of sets, while the regularity theory uses chains of relative cycles that are fine in the flat norm (Section~\ref{ch:regularity}). In this appendix we pass from the former to the latter on slightly smaller annuli, without changing the approximating sets. We work in a fixed coordinate ball, or in a Fermi half-ball centered at a point of $\partial M$, with fixed metric comparison constants.

\begin{lemma}\label{lem:filling}
Let $B$ be such a ball. Every relative cycle $\sigma$ of finite mass supported in $\overline B$ is the relative boundary $T_Q$ of a unique Caccioppoli set $Q\subset\overline B$, and $\Vol(Q)\le c_B\mathbf M(\sigma)$. There is $q_0>0$, depending on $B$ and on an annulus $A=A(p;s,t)\subset B$, such that if $\operatorname{spt}\sigma\subset\overline A$ and $\mathbf M(\sigma)<q_0$, then $Q\subset\overline A$.
\end{lemma}

\begin{proof}
In a full coordinate ball, coning from the center of the ball gives an $(n+1)$-dimensional flat chain with boundary $\sigma$ and mass bounded by a chart constant times $\mathbf M(\sigma)$. The cone stays in $\overline B$. A top-dimensional flat chain mod $2$ is represented by the indicator of a set, and finite boundary mass gives finite perimeter. In a half-ball, use an integral representative of the relative class, reflect across the flattened boundary, cone the resulting cycle and restrict to the half-ball. One may take integral representatives with wall corrections of arbitrarily small mass~\cite[Lemma~3.1 and Proposition~3.2]{GLWZ20}; the reflected mod $2$ chain cancels these corrections. Two fillings differ by a compactly supported set without relative boundary in the connected set $\intM$, hence by a null set. If $\operatorname{spt}\sigma\subset\overline A$, the filling has constant phase on the inner ball $B_s(p)$ and is empty in the exterior component of the annulus. The volume bound excludes phase one on the inner ball once $c_B\mathbf M(\sigma)<\Vol(B_s(p))$.
\end{proof}

\begin{lemma}\label{lem:set-to-mass}
Let $A_1\Subset A_2$ be annuli in $B$, let $K\subset A_2$ be a compact set containing all fillings in Lemma~\ref{lem:filling} of cycles supported in $\overline{A_1}$, and let $C_K$ be the constant of Lemma~\ref{lem:fine-chains}. If $E$ is $\epsilon$-almost minimizing in $A_2$ and $0<q<\min\{q_0,\epsilon/(16C_K+16)\}$, then there is no chain $T_E=\tau_0,\dots,\tau_m$ with $\tau_i-T_E$ supported in $\overline{A_1}$, $\mathbf M(\tau_i-\tau_{i-1})\le q$, $\mathbf M(\tau_i)\le\mathbf M(T_E)+q$ and $\mathbf M(\tau_m)<\mathbf M(T_E)-\epsilon$.
\end{lemma}

\begin{proof}
Given such a chain, Lemma~\ref{lem:filling} fills $\tau_i-\tau_{i-1}$ by a set $Q_i\subset K$, and $E_i=E_{i-1}\triangle Q_i$, $E_0=E$, satisfies $T_{E_i}=\tau_i$. Join $E_{i-1}$ to $E_i$ by Proposition~\ref{prop:mass-path}. The resulting mass-continuous path changes only in $K$ and has height at most $\mathbf M(T_E)+q+(C_K+1)q<\Per(E)+\epsilon/8$, and it ends at $E_m$ with $\Per(E_m)<\Per(E)-\epsilon$. This contradicts Definition~\ref{def:am}.
\end{proof}

\begin{lemma}\label{lem:flat-to-mass}
Fix annuli $W\Subset B'$ in $B$, a Caccioppoli set $E$ with $\tau=T_E$, and $L_0,\delta>0$. There is $\theta>0$ such that any relative cycles $\sigma_1,\sigma_2$ with
\[
\operatorname{spt}(\sigma_i-\tau)\subset\overline W,\qquad \mathbf M(\sigma_i)\le L_0,\qquad \mathcal F(\sigma_1-\sigma_2)<\theta
\]
are joined by a chain $\sigma_1=\zeta_0,\dots,\zeta_N=\sigma_2$ with $\zeta_k-\tau$ supported in a fixed compact subset of $B'$, $\mathbf M(\zeta_k)\le L_0+\delta$ and $\mathbf M(\zeta_k-\zeta_{k-1})<\delta$.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:filling}, each such $\sigma$ is $T_{E\triangle Q}$ with $Q\subset\overline B$. The mass bound gives a uniform perimeter bound on $Q$, and the support condition on $\sigma-\tau$ is closed since it is imposed on $\overline W$. Thus the class is flat-compact by $BV$ compactness. It suffices to show that every $\sigma_0$ has a flat neighborhood whose members are joined to $\sigma_0$ by such chains. A finite cover and a Lebesgue number then give $\theta$, by concatenating two chains through a common center.

Suppose $\sigma_j\to\sigma_0$ in flat norm, and write $\sigma_i=T_{E\triangle Q_i}$ as above. The correction sets $Q_j$ converge to $Q_0$ in $L^1$ by compactness and uniqueness. Their indicators are constant on the inner component of the complement of $\overline W$, so they agree there for large $j$. All corrections vanish on the exterior component. The fillings $E\triangle Q_j$ and $E\triangle Q_0$ therefore agree outside $\overline W$, and the cell replacements can be confined to the buffered annulus. After taking a subsequence the varifolds of $\sigma_j$ converge to $V^\flat$ with $|V^\flat|\ge|\sigma_0|$ in the chart. Let $\alpha=\delta/100$.

If every atom of $V^\flat$ has mass at most $\alpha$, cover the change region by boxes of $|V^\flat|$-mass less than $2\alpha$ with generic faces and pass from $\sigma_j$ to $\sigma_0$ cell by cell, ordering the cells as in Lemma~\ref{lem:cell-interpolation}. The completed-cell vertices have mass at most $\max\{\mathbf M(\sigma_j),\mathbf M(\sigma_0)\}$ plus face terms that tend to zero with $\Vol(E_j\triangle E_0)$, and consecutive vertices differ in mass by at most $5\alpha$ plus such terms.

Atoms of mass larger than $\alpha$ are finitely many. Around each of them choose radii $r_j\to0$ such that the spherical slice $R_j$ of $\sigma_j$ satisfies $r_j\mathbf M(R_j)\to0$ and the mass of $\sigma_j$ in the ball tends to the mass of the atom. Replacing $\sigma_j$ inside the ball by its image under the homothety of ratio $\lambda\in[0,1]$ plus the cone over $R_j$ in the remaining shell gives a path of set boundaries whose mass does not increase, by the estimates of~\cite[Lemmas~B.4 and~B.5]{LZ17}; at $\lambda=0$ the atom is removed and the flat limit is unchanged. After removing all large atoms we are in the previous case. This is the codimension one version, for boundaries of sets in an annular region, of the interpolation lemma~\cite[Lemma~B.1]{LZ17}.
\end{proof}

\begin{proposition}\label{prop:norm-bridge}
Let $E_j$ be $\epsilon_j$-almost minimizing in an annulus $A$, with $\Per(E_j)\le\Lambda$, and let $A_0\Subset A$ be a smaller concentric annulus. There are $\delta_j\to0$ such that $T_{E_j}\in\mathscr A_n(A_0;\epsilon_j,\delta_j;\mathcal F)$ for all large $j$.
\end{proposition}

\begin{proof}
Insert $A_0\Subset A_1\Subset A$. By Lemma~\ref{lem:set-to-mass} with $A_2=A$ there are $q_j\to0$ such that $T_{E_j}$ admits no mass chain in $A_1$ of fineness $q_j$ and ceiling $\mathbf M(T_{E_j})+q_j$ lowering the mass by more than $\epsilon_j$. Apply Lemma~\ref{lem:flat-to-mass} with $W=A_0$, $B'=A_1$, $\tau=T_{E_j}$, $L_0=\mathbf M(T_{E_j})+q_j/4$ and $\delta=q_j/2$, obtaining $\theta_j$, and choose $0<\delta_j<\min\{\theta_j,q_j/4\}$. A flat chain in $A_0$ of fineness $\delta_j$ and ceiling $\mathbf M(T_{E_j})+\delta_j$ has vertices of mass at most $L_0$. Interpolating each step by Lemma~\ref{lem:flat-to-mass} gives a mass chain in $A_1$ of fineness at most $q_j/2$ and ceiling at most $\mathbf M(T_{E_j})+3q_j/4$, with the same final cycle. Hence the final mass is at least $\mathbf M(T_{E_j})-\epsilon_j$.
\end{proof}

The approximating sets are not changed in this appendix. In particular their total perimeters, their local varifold limit and the augmented critical state from which they were selected are retained.

\providecommand{\bysame}{\leavevmode\hbox to3em{\hrulefill}\thinspace}
\providecommand{\MR}{\relax\ifhmode\unskip\space\fi MR }
\providecommand{\MRhref}[2]{%
  \href{http://www.ams.org/mathscinet-getitem?mr=#1}{#2}
}
\providecommand{\href}[2]{#2}


\begin{thebibliography}{GLWZ21}

\bibitem[ACS18]{ACS18}
Lucas Ambrozio, Alessandro Carlotto, and Ben Sharp, \emph{Compactness analysis
  for free boundary minimal hypersurfaces}, Calc. Var. Partial Differential
  Equations \textbf{57} (2018), no.~1, 22.

\bibitem[AFP00]{AFP00}
Luigi Ambrosio, Nicola Fusco, and Diego Pallara, \emph{Functions of bounded
  variation and free discontinuity problems}, Oxford Mathematical Monographs,
  Oxford University Press, New York, 2000.

\bibitem[BBI01]{BBI01}
Dmitri Burago, Yuri Burago, and Sergei Ivanov, \emph{A course in metric
  geometry}, Graduate Studies in Mathematics, vol.~33, American Mathematical
  Society, Providence, RI, 2001.

\bibitem[CL20]{CL20}
Gregory~R. Chambers and Yevgeny Liokumovich, \emph{Existence of minimal
  hypersurfaces in complete manifolds of finite volume}, Inventiones
  mathematicae \textbf{219} (2020), no.~1, 179--217.

\bibitem[DLT13]{DLT13}
Camillo De~Lellis and Dominik Tasnady, \emph{{The existence of embedded minimal
  hypersurfaces}}, Journal of Differential Geometry \textbf{95} (2013), no.~3,
  355 -- 388.

\bibitem[GLWZ21]{GLWZ20}
Qiang Guang, Martin Man-chun Li, Zhichao Wang, and Xin Zhou, \emph{Min-max
  theory for free boundary minimal hypersurfaces {II}: general {Morse} index
  bounds and applications}, Math. Ann. \textbf{379} (2021), 1395--1424.

\bibitem[GLZ20]{GLZ20}
Qiang Guang, Martin Man-chun Li, and Xin Zhou, \emph{Curvature estimates for
  stable free boundary minimal hypersurfaces}, J. Reine Angew. Math.
  \textbf{759} (2020), 245--264.

\bibitem[GWZ21]{GWZ21}
Qiang Guang, Zhichao Wang, and Xin Zhou, \emph{Compactness and generic
  finiteness for free boundary minimal hypersurfaces ({I})}, Pacific J. Math.
  \textbf{310} (2021), no.~1, 85--114.

\bibitem[Li26]{Li-I}
Xinze Li, \emph{Free boundary min-max theory in complete {R}iemannian
  manifolds}, 2026, Preprint.

\bibitem[LZ21]{LZ17}
Martin Man-chun Li and Xin Zhou, \emph{Min-max theory for free boundary minimal
  hypersurfaces {I}: {R}egularity theory}, J. Differential Geom. \textbf{118}
  (2021), no.~3, 487--553, Numbered references use
  \href{https://arxiv.org/abs/1611.02612v3}{arXiv:1611.02612v3}.

\bibitem[MN16]{MN16}
Fernando~C. Marques and Andr\'e Neves, \emph{Morse index and multiplicity of
  min-max minimal hypersurfaces}, Camb. J. Math. \textbf{4} (2016), no.~4,
  463--511.

\end{thebibliography}
\end{document}